\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage[margin=1.08in]{geometry}
\usepackage{microtype,enumitem,booktabs,array,longtable}
\DeclareMicrotypeSet{articletext}{encoding=T1,family={rm*,sf*}}
\UseMicrotypeSet[expansion]{articletext}
\usepackage{xurl}
\usepackage[hidelinks,hypertexnames=false,bookmarksdepth=2]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\setlist[enumerate]{leftmargin=2.3em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Lie}{Lie}

\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\SL}{SL}

\hypersetup{pdftitle={Wavefront Sets of Tempered Representations and Multiplicity One for E7-ad/GE6 and GE6/F4},pdfauthor={Yuxuan Ge}}
\title[Wavefront Sets and Multiplicity One]{Wavefront Sets of Tempered Representations\\ and Multiplicity One for $E_7^{\mathrm{ad}}/\mathrm{GE}_6$ and $\mathrm{GE}_6/F_4$}
\author{Yuxuan Ge}
\date{}
\begin{document}
\begin{abstract}
Let $F$ be a non-Archimedean local field of characteristic zero. We prove the multiplicity-one property for the split symmetric pairs $E_7^{\mathrm{ad}}/\mathrm{GE}_6$ and $\mathrm{GE}_6/F_4$.
Our proof for $E_7^{\mathrm{ad}}/\mathrm{GE}_6$ combines Harish--Chandra descent with the Langlands classification, reducing the passage from the Gelfand--Kazhdan inequality to multiplicity one to the vanishing of $\mathrm{GE}_6(F)$-invariant linear forms on positive standard modules of $E_7^{\mathrm{ad}}(F)$ induced from the maximal parabolic with Levi subgroup $\mathrm{GE}_6$. To establish this vanishing, we prove a general theorem on wavefront sets of tempered representations: for any connected reductive group over $F$, every rational nilpotent orbit in the wavefront set of an irreducible tempered representation is $F$-distinguished. This generalizes results of M\oe glin for classical groups and provides a non-Archimedean analogue of a theorem of Harris. Using the Blanc--Delorme extension theorem on parabolically induced representations, we deduce multiplicity one for $\mathrm{GE}_6/F_4$ from that for $E_7^{\mathrm{ad}}/\mathrm{GE}_6$. As a consequence, we establish the Gelfand property for both $E_6^{\mathrm{sc}}/F_4$ and $E_6^{\mathrm{ad}}/F_4$, extending the multiplicity-one result of Baki\'c, Gan and Savin for irreducible Hermitian representations of $E_6^{\mathrm{sc}}(F)$.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\newpage
\section{Introduction}

Let $k$ be either $\mathbb C$ or a non-Archimedean local field of characteristic zero. Let $\mathbf G$ be a connected reductive group over $k$ and $\theta$ an involution of $\mathbf G$ defined over $k$. Following Helminck \cite{Helminck}, we call $\mathbf G/\mathbf H$ a symmetric space if $\mathbf H$ is a Zariski-open $k$-subgroup of $\mathbf G^\theta$; equivalently,
\[
 (\mathbf G^\theta)^\circ\subseteq\mathbf H\subseteq\mathbf G^\theta.
\]
Here $\mathbf G^\theta$ denotes the fixed subgroup and $(\mathbf G^\theta)^\circ$ its identity component. A basic question in the representation theory of symmetric spaces is whether $\mathbf H(k)$-invariant linear forms on irreducible representations of $\mathbf G(k)$ are unique up to scalar.

For a closed $k$-subgroup $\mathbf J$ of $\mathbf G$, write $G=\mathbf G(k)$ and $J=\mathbf J(k)$. Given an irreducible admissible complex representation $\pi$ of $G$, put
\[
 m_J(\pi)=\dim_{\mathbb C}\Hom_J(\pi,\mathbf1),
\]
where $\mathbf1$ is the trivial representation of $J$. We work with Casselman--Wallach representations and continuous linear forms over $\mathbb C$, and with smooth admissible representations and algebraic linear forms over non-Archimedean fields. We say that $(G,J)$ is a Gelfand pair, or has GP1, if $m_J(\pi)\leq1$ for every such $\pi$. The Gelfand--Kazhdan method typically yields the product inequality
\begin{equation}\label{intro:gp2}
 m_J(\pi)m_J(\pi^\vee)\leq1,
\end{equation}
known as GP2, where $\pi^\vee$ denotes the contragredient. To pass from GP2 to GP1, one must still control the multiplicity when the contragredient period space vanishes.

For complex symmetric pairs, Li, Xiao and Yu prove regularity and deduce GP2 and unitary multiplicity one for good pairs \cite[Theorem~1.1, Corollary~1.2 and Proposition~8.1]{LiXiaoYuV2}; see also \cite[Theorems~1.1--1.2 and \S7]{LiXiaoYuV1}. In our earlier work \cite[Theorem~1.1(i) and Proposition~6.4]{GeComplex}, we establish regularity and GP1 for every symmetric pair $(\mathbf G,\mathbf G^\theta)$ with $\mathbf G$ a connected complex reductive group. For connected $\mathbf G$, the multiplicity-one result also holds for every symmetric space $\mathbf G/\mathbf H$ in the sense defined above.\footnote{Pull back the irreducible Casselman--Wallach representation to the canonical central cover. Its restriction to the simply connected derived factor is irreducible, since the central torus acts by scalars. The fixed subgroup of that factor under the lifted involution is connected by Steinberg's theorem \cite[Theorem~8.1]{SteinbergEndo}, and its image lies in $(\mathbf G^\theta)^\circ$. Applying \cite[Proposition~6.4]{GeComplex} to the derived factor bounds the dimension of the $\mathbf H(\mathbb C)$-period space.}

One of the exceptional cases in the complex proof is EVII, whose ambient group is of type $E_7$ and whose connected symmetric subgroup has derived type $E_6$. The usual Archimedean trace criterion does not apply, and we use transverse slices instead \cite[Theorem~5.1, \S5.3]{GeComplex}. This case led us to ask whether GP1 also holds for the split $p$-adic symmetric pair of type EVII.

Let $F$ be a finite extension of $\mathbb Q_p$. We answer this question for the split pair $E_7^{\mathrm{ad}}/\mathrm{GE}_6$, where $E_7^{\mathrm{ad}}$ is the adjoint group of type $E_7$ and $\mathrm{GE}_6$ is the cubic-norm similitude group of the split Albert algebra. In the course of the proof we establish a general theorem on wavefront sets of tempered representations. The EVII result also yields GP1 for the split symmetric pair of type EIV.

\subsection{Main results}

Let $\mathbf G=E_7^{\mathrm{ad}}$ be split over $F$ and put $G=\mathbf G(F)$. Fix a split pinning and, in Bourbaki numbering, let $\mathbf P_7=\mathbf M_7\mathbf N_7$ be the standard maximal parabolic obtained by omitting node seven, with Levi subgroup $\mathbf M_7$ and unipotent radical $\mathbf N_7$. Let $\theta$ be the involution of type EVII specified in Section~\ref{p:groups}. Its fixed group has identity component $\mathbf M_7$:
\[
 \mathbf H=\mathbf G^\theta,\qquad
 \mathbf H_0=\mathbf H^\circ=\mathbf M_7.
\]
Write $H=\mathbf H(F)$, $H_0=\mathbf H_0(F)$, $\mathbf M=\mathbf M_7$ and $M=\mathbf M(F)=H_0$. As explained in Section~\ref{ti:section}, $\mathbf M$ identifies with $\mathrm{GE}_6$.

\begin{theorem}\label{intro:evii}
For every irreducible smooth admissible complex representation $\pi$ of $E_7^{\mathrm{ad}}(F)$,
\[
 \dim_{\mathbb C}\operatorname{Hom}_{\mathrm{GE}_6(F)}(\pi,\mathbf1)\leq 1.
\]
\end{theorem}

In particular, since $H_0\subseteq H$, multiplicity one also holds for the full fixed subgroup.

We next consider the symmetric pair of type EIV. Let $\mathbf K=F_4$ be the automorphism group of the split Albert algebra, viewed as a subgroup of $\mathrm{GE}_6$, and put $K=\mathbf K(F)$. As an application of Theorem~\ref{intro:evii}, we obtain the following result.

\begin{theorem}\label{intro:ge6}
For every irreducible smooth admissible complex representation $\sigma$ of $\mathrm{GE}_6(F)$,
\[
 \dim_{\mathbb C}\operatorname{Hom}_{F_4(F)}(\sigma,\mathbf1)\leq1.
\]
\end{theorem}

Corollary~\ref{cf:corollary} deduces GP1 for the split simply connected and adjoint forms, $E_6^{\mathrm{sc}}/F_4$ and $E_6^{\mathrm{ad}}/F_4$. The results for EVII and EIV hold over every finite extension of $\mathbb Q_p$, including residue characteristics two and three.

\subsection{Relation to previous work}

Gan and G\'omez studied the unitary spectrum of $E_6/F_4$ through the $\operatorname{SL}_3\times E_6$ dual pair \cite[\S9]{GG}, and Baki\'c--Gan--Savin developed the similitude framework \cite{BGS}. For split $E_6^{\mathrm{sc}}$, Baki\'c, Gan, and Savin prove multiplicity one for irreducible hermitian representations ($\overline\pi\simeq\pi^\vee$) and characterize nonvanishing by theta lifts of Whittaker-generic $\operatorname{SL}_3$ representations \cite[Theorem~B, Proposition~9.5, and Theorem~9.6]{BGSSL3_2026}. Theorem~\ref{intro:ge6} and Corollary~\ref{cf:corollary} give the multiplicity bound without the hermitian assumption.

\subsection{From GP2 to GP1}

We first prove~\eqref{intro:gp2} for $J=H_0$ by Harish--Chandra descent, using the method of Aizenbud and Gourevitch \cite{AG}. The main points in Section~\ref{p:descent} are the stability of the closed rational double cosets, for which we use the cohomological approach of Carmeli \cite[\S4]{Carmeli}, and the non-Archimedean trace criterion \cite[Proposition~7.3.7]{AG} for their normal representations. If $\pi$ is tempered, unitarity gives $\pi^\vee\simeq\overline\pi$, so the two period spaces have the same dimension and GP1 follows.

For non-tempered $\pi$, write $\pi$ as the Langlands quotient of a positive standard module \cite[Theorem~3.5]{Konno}. Every proper standard Levi of split adjoint $E_7$ has connected split center. Except for $\mathbf M_7$, whose derived type is $E_6$, the simple derived factors of a proper standard Levi have type $A$ or $D$. For these other Levis, rational Chevalley duality, the identity $w_0(E_7)=-1$ for the longest Weyl group element, and duality for opposite standard modules identify $\pi^\vee$ with $\pi$. Again GP1 follows from GP2.

The case of $\mathbf M=\mathbf M_7$ requires a different argument: we prove that the positive standard modules induced from this Levi have no $H_0$-periods.

Let $f:\mathbf M\to\mathbb G_m$ be the cubic-norm multiplier under the identification with $\mathrm{GE}_6$. Put $P_7=\mathbf P_7(F)$ and write $i_{P_7}^G$ for normalized parabolic induction. For $u\in\mathbb R$ we use the twist $\sigma|f|^u=\sigma\otimes |f|^u$, where $|\cdot|$ is the normalized absolute value of $F$.

\begin{theorem}\label{intro:vanishing}
Let $\sigma$ be an irreducible tempered representation of $M=\mathbf M(F)$ and let $u>0$. Then
\[
 \operatorname{Hom}_{H_0}
 \bigl(i_{P_7}^G(\sigma|f|^u),\mathbf1\bigr)=0.
\]
Consequently every quotient of this standard module has zero $H_0$- and $H$-periods.
\end{theorem}

The filtration attached to the ten $H_0$-orbits on $(\mathbf G/\mathbf P_7)(F)$ reduces the proof to periods on the inducing Levi and its subgroups. Central characters and the tempered Jacquet-exponent criterion leave four possible contributions: an $F_4$-period, a period on a Jacquet module for a Levi of derived type $D_5$, and two character periods for the symmetric pair of type EIII at $u=5/6$. To rule these out we need information about the wavefront set of $\sigma$ even when it is nongeneric.

\subsection{Wavefront sets and moment images}

By the moment-support theorem of Gourevitch and Sayag \cite[Theorem~B and Corollary~C]{GS}, each of these periods, if nonzero, forces the Whittaker support of $\sigma$ to lie in the local closure of a rational moment image (Section~\ref{mv:section}). This raises the question of which rational nilpotent orbits can occur in the Whittaker support of a tempered representation.

For a connected reductive $F$-group $\mathbf R$, by a rational nilpotent orbit we mean an $\mathbf R(F)$-orbit of nilpotent elements in $\Lie(\mathbf R)(F)$. Given a smooth representation $\rho$ of $\mathbf R(F)$, its generalized Whittaker orbits are the rational nilpotent orbits with nonzero neutral generalized Whittaker quotient (Section~\ref{wt:section}). The Whittaker support consists of the maximal such orbits in the local closure order. A rational nilpotent orbit is $F$-distinguished if it meets no Lie algebra of a Levi factor of a proper $F$-parabolic subgroup of $\mathbf R$.

For connected reductive $F$-groups, the M\oe glin--Waldspurger character theorem \cite[Theorem~I.16 and Corollary~I.17]{MoeglinWaldspurger}, extended to residue characteristic two by Varma \cite[Theorem~1(i)--(ii)]{Varma}, identifies the Whittaker support with the wavefront set, namely the maximal rational nilpotent orbits with nonzero coefficients in the local character expansion. M\oe glin proves that these orbits are $F$-distinguished for tempered representations of symplectic and full orthogonal groups \cite[\S2.8, Corollaire]{Moeglin}, and notes that the same follows from the classifications for $\operatorname{GL}_n$ and $\operatorname{SL}_n$ \cite[p.~1316]{Moeglin}. For general groups, Gomez, Gourevitch, and Sahi prove distinguishedness in the quasi-cuspidal case \cite[Theorem~1.3]{GGS}. Harris establishes the corresponding result for tempered representations of real reductive algebraic groups \cite[Theorem~1.1 and Corollary~1.2]{Harris}; see also the survey of Gourevitch and Sahi \cite{GourevitchSahiSurvey}.

The following theorem establishes the corresponding statement for arbitrary connected reductive groups over $F$.

\begin{theorem}\label{intro:whittaker}
Let $\mathbf R$ be a connected reductive $F$-group and let $\rho$ be an irreducible smooth admissible tempered representation of $\mathbf R(F)$. Every maximal rational generalized Whittaker orbit of $\rho$ is $F$-distinguished, where maximality is taken in the local-topological closure ordering on rational nilpotent orbits.
\end{theorem}

The proof of Theorem~\ref{intro:whittaker} starts with a nondistinguished orbit and a noncentral rational cocharacter centralizing a rational $\mathfrak{sl}_2$-triple. Deforming the neutral Whittaker quotient in the two opposite directions leads to twisted quotients of opposite Jacquet modules. We transport a torus eigenline from one endpoint to the other using the maximal-orbit comparisons of Gomez--Gourevitch--Sahi \cite[Theorem~1.5 and \S4]{GGS}, keeping track of the root-exchange determinants. The tempered Jacquet-exponent criterion then imposes incompatible inequalities on the resulting endpoint characters \cite[\S I.3 and Proposition~III.2.2]{Waldspurger}. The argument in \cite[\S\S8.4--8.5]{GeFive} uses polarization exchange and the exponent criterion in one direction for the principal nilpotent orbit of a $D_5$ Levi of $\mathrm{GE}_6$.

For the application to EVII, it remains to show that the relevant moment-image closures contain no $F$-distinguished nilpotent orbits. Dimension bounds reduce the problem to a small collection of geometric orbits in type $E_6$. The main rational issue arises for the orbit of Bala--Carter type $D_4(a_1)$. Over this orbit, the partial Springer map onto the closure of the geometric orbit of type $A_4$ has a fiber with three geometric connected components \cite[Table~8]{Westaway}, \cite[\S8.2]{FJLS}. At the rational forms with anisotropic triple centralizer in the derived group, Galois permutes the three components transitively, so the fiber has no rational point. The remaining candidates meet proper rational Levis. This yields the vanishing of the four periods by Theorem~\ref{intro:whittaker}.

\subsection{Transfer to EIV}

Conjugating the EVII involution so that it interchanges $\mathbf P_7$ and its opposite, we obtain an open orbit of the base point on $\mathbf G/\mathbf P_7$ under the connected fixed subgroup, with stabilizer $M$-conjugate to $K$. The extension theorem of Blanc and Delorme \cite[Theorems~2.7 and~2.8]{BlancDelorme} then embeds the $K$-period space of an irreducible admissible representation $\sigma$ of $M$ into the corresponding EVII period space of a parabolically induced representation of $G$. We may choose the induction parameter so that the latter is irreducible \cite[Theorem~4.2]{Takanashi}; Theorem~\ref{intro:evii} gives the desired bound.

\subsection{Notation and conventions}

Unless otherwise specified, all algebraic groups from this point onward are defined over $F$. We use boldface letters for algebraic groups and plain letters for their groups of $F$-points, for example $R=\mathbf R(F)$. We write $\Lie(\mathbf R)$ for the algebraic Lie algebra, $\mathfrak r=\Lie(\mathbf R)(F)$ for its space of $F$-points, $Z(\mathbf R)$ for the center and $\mathbf R_{\mathrm{der}}$ for the derived subgroup. For a split maximal torus $\mathbf T$, $X^*(\mathbf T)$ and $X_*(\mathbf T)$ denote its character and cocharacter lattices, with their usual pairing $\langle\cdot,\cdot\rangle$. We fix a nontrivial smooth unitary additive character $\psi_F$ of $F$.

For the chosen pinning of $\mathbf G$, let $\mathbf T\subset\mathbf B$ be its maximal torus and Borel subgroup, with simple roots $\alpha_1,\ldots,\alpha_7$ and corresponding fundamental weights and coweights $\omega_i,\omega_i^\vee$. Set $\lambda=\omega_7^\vee:\mathbb G_m\to\mathbf T$, so $\theta=\operatorname{Int}(\lambda(-1))$, with $\operatorname{Int}$ denoting conjugation. The group $X^*(\mathbf M)$ is generated by the multiplier $f=2\omega_7$, and $f(\lambda(t))=t^3$. Write $\varpi$ for a uniformizer of $F$ and $q$ for the residue-field cardinality, so $|\varpi|=q^{-1}$. For a parabolic $\mathbf P=\mathbf L\mathbf U$ with Levi subgroup $\mathbf L$ and unipotent radical $\mathbf U$, put $P=\mathbf P(F)$, $U=\mathbf U(F)$ and write $i_P^G$ for normalized parabolic induction. The normalized Jacquet module is $r_P(\pi)=\delta_P^{-1/2}\pi_U$, with $\delta_P$ the modulus character of $P$ and $\pi_U$ the $U$-coinvariants.

Representations are smooth and complex; periods are algebraic invariant linear functionals unless a character is specified, and $\pi^\vee$ denotes the smooth contragredient. Distributions on an $F$-analytic space are linear functionals on the space of locally constant compactly supported test functions. A superscript $F$ on a closure denotes closure in the local topology, as opposed to the Zariski topology. Numbered references to \cite{AG} use the corrected arXiv version specified in the bibliography.

\subsection{Organization of the paper}

Section~\ref{wt:section} proves the general theorem on wavefront sets. Section~\ref{ti:section} identifies the Albert similitude group and its symmetric subgroup of type $F_4$. Sections~\ref{gd:groups} and~\ref{p:descent} describe the split EVII pair and establish GP2 by rational descent.

Sections~\ref{geo:section}--\ref{pf:section} are devoted to the vanishing theorem for the positive standard modules: rational incidence geometry in type $E_6$, the exclusion of tempered periods by the moment-support theorem, and the orbit filtration on the Freudenthal variety.

Section~\ref{ec:section} completes the proof of GP1 for EVII using the Langlands classification. Sections~\ref{op:section} and~\ref{cf:section} obtain the EIV results for the similitude, simply connected and adjoint groups.

\subsection*{AI disclosure}

ChatGPT and Claude were used to assist with mathematical exploration, the development of the arguments, and the preparation and revision of the manuscript. The author takes responsibility for the content of the paper.

\section{Wavefront sets of tempered representations}
\label{wt:section}

We begin with the proof of Theorem~\ref{intro:whittaker}. If a maximal rational Whittaker orbit meets the Lie algebra of a proper $F$-Levi, a cocharacter of the split center of the Levi allows us to deform the neutral Whittaker quotient in two opposite directions. Using \cite[Theorem~1.5]{GGS}, we compare the ordinary torus actions along these deformations. We then pass to the normalized Jacquet actions, keeping track of the modulus characters.

Throughout this section $F$ is any finite extension of $\mathbb Q_p$,
$\mathbf K$ is a connected reductive $F$-group, $K=\mathbf K(F)$,
and $\mathfrak k=\Lie(\mathbf K)(F)$. Fix a nondegenerate invariant
symmetric $F$-bilinear form $B$ on $\mathfrak k$ and a nontrivial
smooth additive character $\psi_F$. We identify $\mathfrak k$ with
its dual by $B$. Nilpotent elements have zero central component.
Closures of rational nilpotent orbits are always taken in the local topology.

\subsection{Whittaker quotients and rational distinguishedness}

For a unipotent subgroup $U$ and a smooth character $\chi$, set
\[
 \pi_{U,\chi}
 =\pi/\operatorname{span}_{\mathbb C}
       \{\pi(u)v-\chi(u)v:u\in U,\ v\in\pi\}.
\]
Elements of the normalizer of $U$ that preserve $\chi$ act on this
quotient by the ordinary action induced from $\pi$, without a
half-density twist.

Let $(e,h,f)$ be an $F$-rational $\mathfrak{sl}_2$-triple, and write
$\mathfrak k^h_j$ for its $h$-weight spaces. The alternating form
$\omega_f(X,Y)=B(f,[X,Y])$ is symplectic on $\mathfrak k^h_1$.
For a rational Lagrangian $\ell\subset\mathfrak k^h_1$, put
\[
 \mathfrak n_{h,\ell}=\ell\oplus\mathfrak k^h_{\ge2},\qquad
 N_{h,\ell}=\exp(\mathfrak n_{h,\ell}),\qquad
 \psi_f(\exp X)=\psi_F(B(f,X)).
\]
The neutral generalized Whittaker quotient is
$\pi_{N_{h,\ell},\psi_f}$. Its vector-space isomorphism class is
independent of the rational triple and polarization. Its ordinary
torus action can depend on the polarization. For $f=0$ the zero
triple gives the neutral quotient $\pi$.

By a rational semisimple element we mean an element whose adjoint action is
$F$-diagonalizable with rational eigenvalues. Such an element $S$
with $[S,f]=-2f$ defines a Whittaker pair. A maximal isotropic
subspace of $\mathfrak k^S_{\ge1}$ for $\omega_f$, containing its
radical, gives a polarized realization of its degenerate quotient.
We use the polarized realizations of \cite[\S2.5 and Lemma~4.8]{GGS}
with additive character $\psi_F^{-1}$. For $\varphi=B(f,-)$ their character
$\chi_\varphi$ is then $\psi_f^{-1}$, and
$(\pi\otimes\chi_\varphi)_L$ is our $\pi_{L,\psi_f}$.
Changing $\psi_F$ to $\psi_F(c\,\cdot)$, with $c\in F^\times$,
relabels the orbits by scalar multiplication, a homeomorphism of the
rational nilpotent cone that preserves membership in proper rational
Levis.

Write $\operatorname{WO}(\pi)$ for the rational nilpotent $K$-orbits
with nonzero neutral quotient and $\operatorname{WS}(\pi)$ for the
maximal elements of this set under
\[
 \mathcal O_1\le\mathcal O_2
 \quad\Longleftrightarrow\quad
 \mathcal O_1\subset\overline{\mathcal O_2}^{\,F}.
\]
When considering a support inclusion in $\mathfrak k$, we also use
$\operatorname{WO}(\pi)$ for the union of these orbits. An orbit is
\emph{$F$-distinguished} if it meets no Lie algebra of a Levi factor
of a proper $F$-parabolic of $\mathbf K$.

\begin{theorem}\label{wt:distinguished}
Let $\pi$ be an irreducible smooth admissible tempered representation
of $K$. Every orbit in $\operatorname{WS}(\pi)$ is $F$-distinguished.
\end{theorem}

We first recall the comparison theorem with respect to the local
closure order on rational orbits, taking care to retain the individual
maps. These maps will allow us to follow a single eigenline through
the successive changes of polarization.

\begin{lemma}[Maximal-orbit comparison]\label{wt:comparison}
Suppose $Kf\in\operatorname{WS}(\pi)$, where $\pi$ is irreducible
smooth admissible. Let $Z$ be rational semisimple and centralize a
rational triple $(e,h,f)$. For rational $T\ge0$, the comparison
from the neutral quotient to the quotient for $(h+TZ,f)$ is an
isomorphism. In the critical-parameter construction of
\cite[proof of Proposition~4.11 and equation~(4.9)]{GGS}, each particular
ordinary quotient map and each polarization-change map is an
isomorphism. The same assertion holds for $-Z$.
\end{lemma}

\begin{proof}
The inclusions of \cite[Lemma~4.4]{GGS} give quotient maps induced by
the identity of $\pi$, and \cite[Lemma~4.8]{GGS} supplies the
polarization changes. By Theorem~1.5 of that paper their composite is
an isomorphism for a maximal orbit over $F$. All the maps are
surjective, so each must also be injective. We may use any isomorphisms realizing the
polarization changes. The argument applies to $-Z$ as well.

The contractions in that theorem can be realized in $K$. By
\cite[Corollary~2.19]{GGS}, take an $F$-cocharacter $\nu$ of
$\mathbf K_{\mathrm{ad}}$ whose differential is a positive rational
multiple of the image of $Z$. For the central isogeny
$\mathbf K_{\mathrm{der}}\to\mathbf K_{\mathrm{ad}}$, the
cocharacter lattices of a maximal torus containing $\nu$ and its
inverse image over $\overline F$ differ by finite index. Thus a
positive integral multiple of $\nu$ lifts. The lift $\lambda$ is
unique for that multiple, since any two lifts differ by a morphism
from $\mathbb G_m$ to the finite central kernel. It therefore descends
to $F$. Its weights are a common positive multiple of the $Z$-weights.
In particular it fixes $f$, $e$, and $h$, and its values lie in
$C_{\mathbf K}(S_t)(F)$ for $S_t=h+tZ$. As $z\to0$ in $F^\times$,
$\Ad(\lambda(z))(f+\xi)$ converges to $f$ for $\xi$ of positive
$Z$-weights. For negative weights we instead use $\lambda(z)^{-1}$. In either
case $f$ lies in the local closure of the rational orbit $K(f+\xi)$.

In \cite[Proposition~4.12]{GGS}, the nonzero perturbation $\xi$ has
negative $Z$-weights and belongs to $\mathfrak k^e$. The inverse
lift contracts it within the slice $f+\mathfrak k^e$. The slice and
the geometric orbit of $f$ have complementary tangents at $f$, so
$f$ is isolated in their intersection near $f$. Since the contracted points
are distinct from $f$, we obtain
$f\in\overline{K(f+\xi)}^{\,F}\setminus K(f+\xi)$.

For \cite[Lemma~4.14]{GGS}, put $C=C_{\mathbf K}(S)(F)$, where
$S=h+Z$. The restricted decomposition
\[
 \mathfrak k^S_{-2}
 = (\mathfrak k^S_{-2}\cap\mathfrak k^e)
     \oplus [\mathfrak k^S_0,f]
\]
gives a submersion at $(1,0)$ for the map
$(g,X)\mapsto\Ad(g)(f+X)$ from $C\times(\mathfrak k^S_{-2}\cap
\mathfrak k^e)$ to $\mathfrak k^S_{-2}$. Taking $g$ near $1$ and $X$
near $0$ shows that every point of $Kf$ sufficiently near $f$ in
$\mathfrak k^S_{-2}$ belongs to $Cf$, by the same local slice
property. If $f+\xi$ is in $Kf$, its contracted points are in this
neighborhood for small $z$, so $f+\xi\in Cf$. The argument uses
$\lambda(z)$ for positive $Z$-weights and $\lambda(z)^{-1}$ for
negative $Z$-weights.

In the induction step of \cite[Proposition~4.19]{GGS}, the
perturbation from Lemma~4.10 has $S_1$-weights greater than $-2$ and
$S_t$-weight $-2$ at the first quasi-critical $t>1$. Its $Z$-weights
are therefore negative. The inverse lift gives
$f\in\overline{K(f+\xi)}^{\,F}$, and maximality among quasi-Whittaker
orbits gives $f+\xi\in Kf$. Applying the preceding submersion with
$S_t$ in place of $S$ gives the conjugator in $C_{\mathbf K}(S_t)(F)$
required for induction. Reparametrizing from $S_t$ omits the first
quasi-critical value, so the induction index decreases. These
contractions justify the use of Corollary~4.20 and the local closure
order in the proof of Theorem~1.5.
\end{proof}

\subsection{Ordinary torus actions under root exchange}

\begin{lemma}[Polarization comparison]\label{wt:root-exchange}
Let $H$ be an $F$-Heisenberg group with a fixed nontrivial smooth
central character $\theta$. Let $L,R$ be the inverse images of two
Lagrangians in its symplectic quotient, and let $\chi_L,\chi_R$
extend $\theta$ and agree on $J=L\cap R$. Suppose a cocharacter $a$
preserves $L,R$ and both full characters. Let $(V,\pi)$ be a smooth
$H$-module carrying a compatible smooth action of
$H\rtimes a(F^\times)$. Put $X=L/J$ and $\mathfrak x=\Lie X$.
There is an isomorphism
$T:V_{L,\chi_L}\longrightarrow V_{R,\chi_R}$ such that
\begin{equation}\label{wt:exchange-factor}
 T A_L(z)
 =\left|\det\bigl(\Ad(a(z))|_{\mathfrak x}\bigr)\right|_F
       A_R(z)T,
\end{equation}
where $A_L,A_R$ are the ordinary induced actions. If $L=R$, the
comparison is the identity, and the nontrivial-central-character
hypothesis is unnecessary for this zero-dimensional exchange.
\end{lemma}

\begin{proof}
Both coinvariant spaces factor through the $\theta$-central
quotient of $V$. With compatible Haar measures, the root-exchange
map takes the following integral form
\cite{GourevitchSahiSurvey}. Define
\begin{equation}\label{wt:exchange-integral}
 T[v]_L
   =\int_{J\backslash L}\chi_L(l)^{-1}[\pi(l)v]_R\,dl.
\end{equation}
Agreement of the two characters on $J$ makes the integrand
independent of the representative of the left coset.
For nontransverse polarizations, let $I$ be the image of $J$ in the
symplectic quotient. Restrict to the inverse image of $I^\perp$ and
take the prescribed-character quotient for $J$. This reduces the
calculation to transverse Lagrangians $X=L/J$ and $Y=R/J$ in
$I^\perp/I$.

Given a smooth vector, choose a compact open lattice in $Y$ whose lift
fixes the vector and on which $\chi_R$ is trivial. Commuting its
elements past $l$ and using the target coinvariant relation forces
the integrand to vanish outside the lattice's annihilator in $X$.
The annihilator is compact by nontriviality of the central character
and perfection of the commutator pairing. Thus the integrand is locally
constant with compact support, and the integral is a finite linear
combination of vectors. Translation in $X$, including the factor
$\chi_L(l)^{-1}$, gives
$T[\pi(l_0)v]=\chi_L(l_0)T[v]$ for $l_0\in L$.
Hence the map factors through the source quotient.

Conjugation in $H$ reduces the two compatible extensions of
$\theta$ to the standard ones. Their ratios to standard extensions
define an additive character on the sum of the two Lagrangians.
Extending the linear functional to the symplectic space, we realize
it by the perfect pairing. In a transverse
Schr\"odinger model the two quotient functionals are evaluation and
integration. Fourier inversion makes the two comparisons inverse
with dual Haar measures. The same calculation works with arbitrary
smooth multiplicities. The twisted convolution algebra modulo the
center is, by partial Fourier transform, the algebra of locally
constant compactly supported kernels on $X\times X$. Its local
matrix units identify every nondegenerate module with
$\mathcal S(X)\otimes M$ for a vector space $M$. The two comparisons
act on the oscillator factor and as the identity on $M$.

Finally, apply \eqref{wt:exchange-integral} to $\pi(a(z))v$ and
make the substitution $l=a(z)l'a(z)^{-1}$. Preservation of the full characters
leaves the character factor unchanged. The action on the target is
$A_R(z)$, while the change of variables in Haar measure contributes the
full determinant factor in \eqref{wt:exchange-factor}. Thus a source eigencharacter is divided
by that determinant modulus on the target.
\end{proof}

In the Schr\"odinger model on $\mathcal S(F)$, the dilation
$D_z\phi(t)=\phi(zt)$ acts on evaluation at zero by $1$ and on
integration by $|z|^{-1}$. The modulations integrated in this
comparison have weight $+1$, so
\eqref{wt:exchange-factor} reads $1=|z|\,|z|^{-1}$.

\subsection{Jacquet eigenlines and opposite deformations}

\begin{lemma}[Eigenlines at a Jacquet endpoint]\label{wt:jacquet-eigenline}
Let $\pi$ be an admissible finite-length representation of $K$.
Let $P=MN$ be a rational parabolic, let $a:\mathbb G_m\to A_M$ be
a cocharacter of the split center of $M$, and let $U\subset M$ be
unipotent with character $\chi$. Every nonzero quotient
$Q=(\pi_N)_{U,\chi}$ has an $a(F^\times)$-eigenline. Every such
eigencharacter is the restriction of an ordinary generalized
Jacquet exponent of $\pi_N$.
\end{lemma}

\begin{proof}
Set $J=\pi_N$ with its ordinary $M$-action. By admissibility and
finite length it decomposes as $J=\bigoplus_\eta J_\eta$, where $\eta$
runs over its ordinary generalized $A_M(F)$-exponents
\cite[\S I.3]{Waldspurger}. Since $A_M$ is central in $M$, each
$J_\eta$ is $U$-stable. Decomposing each generator of the twisted
relations along the $J_\eta$ gives a direct sum
\[
 Q=\bigoplus_\eta Q_\eta,\qquad Q_\eta=(J_\eta)_{U,\chi}.
\]
For each $z\in F^\times$, $a(z)-\eta(a(z))$ acts locally nilpotently
on $Q_\eta$, by the corresponding property on $J_\eta$.

If $q\in Q$ is an eigenvector with character $\xi$ of $F^\times$
via $a$, each nonzero component in $Q_\eta$ has the same character
$\xi$. On such a component, local nilpotence forces
$\xi(z)-\eta(a(z))=0$ for every $z\in F^\times$. Thus
$\xi=\eta\circ a$ for any exponent indexing a nonzero component.

To obtain an eigenvector, choose a nonzero $Q_\eta$. The smooth
compact-unit action on the span of any $a(\mathcal O_F^\times)$-orbit
factors through a finite group. For a unit $u$, the local nilpotence
of $a(u)-\eta(a(u))$ therefore makes $a(u)$ act on $Q_\eta$ by
$\eta(a(u))$. For a uniformizer $\varpi$, the locally nilpotent
operator $a(\varpi)-\eta(a(\varpi))$ has nonzero kernel in $Q_\eta$.
A nonzero vector in this kernel is an eigenvector for all of
$a(F^\times)$, since $F^\times=\varpi^{\mathbb Z}\mathcal O_F^\times$.
\end{proof}

We now carry out the two opposite deformations. At each endpoint
we evaluate the exponent on a cocharacter contracting the corresponding
unipotent radical. Since the contracting cocharacters are inverses,
temperedness gives inequalities in opposite directions when both
exponents are expressed in the same coordinate. The determinant
factors in the changes of polarization allow us to compare them.

\begin{proof}[Proof of Theorem~\ref{wt:distinguished}]
Suppose $Kf\in\operatorname{WS}(\pi)$ meets the Lie algebra
$\mathfrak l$ of an $F$-Levi $\mathbf L$ of a proper $F$-parabolic.
Replace $f$ by a $K$-conjugate in $\mathfrak l$. Algebraic Jordan
decomposition is compatible with the inclusion of $\mathfrak l$ in
$\mathfrak k$, as can be seen in a faithful representation of
$\mathbf K$. In $\mathfrak l=\mathfrak z(\mathfrak l)\oplus
[\mathfrak l,\mathfrak l]$ the central component is semisimple and
is part of the semisimple Jordan component, so it vanishes. Thus
$f$ is nilpotent in $[\mathfrak l,\mathfrak l]$. The rational
Jacobson--Morozov theorem in this semisimple Lie algebra gives a triple
$(e,h,f)$ over $F$, with the zero triple when $f=0$.

The centralizer of the split center of $\mathbf L$ is $\mathbf L$,
so that split center contains an $F$-cocharacter $a$ noncentral in
$\mathbf K$. It centralizes the triple. Set $Z=da$ and
\[
 \mathfrak k_{j,m}
 =\{X:[h,X]=jX,\ [Z,X]=mX\},\qquad
 n_{j,m}=\dim_F\mathfrak k_{j,m}.
\]
The $a$-weight spaces are $\mathfrak{sl}_2$-modules, and $B$
perfectly pairs opposite joint weights. Consequently
\begin{equation}\label{wt:weight-symmetry}
 n_{j,m}=n_{-j,m}=n_{j,-m}.
\end{equation}
Define
\begin{equation}\label{wt:weight-sums}
 s=\sum_{m>0}m n_{1,m},\qquad
 b=\sum_{\substack{m>0\\j\ge2}}m n_{j,m},\qquad
 D_0=\frac12\sum_{m>0}m n_{0,m}.
\end{equation}

Choose a rational Lagrangian $\ell_0$ in the symplectic space
$\mathfrak k_{1,0}$ and set
\[
 \mathfrak l_\pm=\mathfrak k^h_{\ge2}\oplus\ell_0
        \oplus\bigoplus_{\pm m>0}\mathfrak k_{1,m},\qquad
 V_\pm=\pi_{\exp(\mathfrak l_\pm),\psi_f}.
\]
These nonzero neutral quotients have ordinary $a$-actions. The
initial map $T_0:V_-\to V_+$ of Lemma~\ref{wt:root-exchange}
integrates $\bigoplus_{m<0}\mathfrak k_{1,m}$, with determinant
$|z|^{-s}$. Therefore, whenever two eigenlines are linked by $T_0$,
their absolute exponents satisfy
\begin{equation}\label{wt:initial-lines}
 \varepsilon_+-\varepsilon_-=s.
\end{equation}

Before computing the determinant factors, we explain the role
of the three sums in~\eqref{wt:weight-sums}. Each deformation contributes $b$ to the ordinary
exponent in its own contracting direction, while normalization
subtracts $b+s+D_0$. Thus the two normalized exponents are
$\varepsilon_+-s-D_0$ and $-\varepsilon_--s-D_0$.
Temperedness forces both to be nonnegative, so the gap between
$\varepsilon_+$ and $\varepsilon_-$ must be at least $2s+2D_0$.
But the initial exchange accounts for only $s$. We now verify
the shifts and construct the linked eigenlines, starting from one
Jacquet endpoint.

\medskip
\noindent\emph{Comparison along the deformation.}
For $S_t=h+tZ$ put
\[
 \mathfrak u_t=\mathfrak k^{S_t}_{\ge1},\qquad
 \mathfrak v_t=\mathfrak k^{S_t}_{>1},\qquad
 \mathfrak w_t=\mathfrak k^{S_t}_1.
\]
The radical of the restricted form is
\[
 \mathfrak d_t
 =\operatorname{rad}(\omega_f|_{\mathfrak u_t})
 =\mathfrak v_t\oplus(\mathfrak w_t\cap\mathfrak k^f),
 \qquad \mathfrak k^f\subset\mathfrak k^h_{\le0}.
\]
Indeed $\omega_f$ pairs only $S_t$-weights summing to two. On
$\mathfrak w_t$ it is $B([f,X],Y)$, and $B$ perfectly pairs the
$S_t$-weights $-1$ and $1$. The vectors annihilated by $f$ are
lowest-weight vectors in the adjoint $\mathfrak{sl}_2$-module.
Define
\[
 \mathfrak l_t=\ell_0+(\mathfrak u_t\cap\mathfrak k^Z_{<0})+\mathfrak d_t,
 \qquad
 \mathfrak r_t=\ell_0+(\mathfrak u_t\cap\mathfrak k^Z_{>0})+\mathfrak d_t.
\]
Opposite $a$-weights pair perfectly in the symplectic quotient,
so these are maximal isotropic subspaces. Their brackets have
$S_t$-degree at least two and lie in $\mathfrak v_t$, so they are
Lie subalgebras.
By isotropy, $\psi_f$ defines a character on each exponential $L_t,R_t$.
Since $a$ fixes $f$, it preserves these characters on the full subgroups.

A parameter is critical when $\mathfrak w_t$ has a nonzero
$a$-weight. There are finitely many, all rational. If $0\le t<T$
and no critical parameter lies in $(t,T)$, then
\[
 \mathfrak l_T
   =\mathfrak r_t\oplus(\mathfrak w_T\cap\mathfrak k^f),
 \qquad \mathfrak v_T\subset\mathfrak r_t.
\]
For $m>0$, $\mathfrak r_t$ contains the joint weight space at
$S_t$-degree at least one; for $m<0$, at degree greater than one.
A vector with $m<0$ of $S_t$-degree one has $h$-weight at least one,
so it lies outside $\mathfrak k^f$. At $T$ the left polarization
contains the negative $a$-weight spaces of $S_T$-degree at least
one, the positive $a$-weight spaces of degree greater than one, and
the positive $a$-weight part of the degree-one radical. This last
part accounts for the difference between $\mathfrak l_T$ and
$\mathfrak r_t$. The zero-weight part is fixed. Brackets in
$\mathfrak l_T$ lie in $\mathfrak v_T$, so $\mathfrak r_t$ is an
ideal with commutative quotient.

Write $Q_t^L=\pi_{L_t,\psi_f}$ and $Q_t^R=\pi_{R_t,\psi_f}$.
The identity of $\pi$ induces the $a$-equivariant map
$q_{t,T}:Q_t^R\twoheadrightarrow Q_T^L$. Its kernel is generated by
the relations from $L_T/R_t$ and vanishes by
Lemma~\ref{wt:comparison}.

At each critical parameter let $T_t:Q_t^L\to Q_t^R$ be the
root-exchange map. The characters restrict from $\psi_f$ and the
torus action is induced from $\pi$. If the exchanged symplectic
quotient has positive dimension, a nonzero commutator pairing
$B(f,[X,Y])$ ranges over $F$ under scaling, so the central character
is nontrivial. Take the Heisenberg quotient and then the common
isotropic quotient, which includes $\ell_0$ and the radical. If the
exchanged space is zero, $T_t$ is the identity.

For positive critical values $t_1<\cdots<t_r<T$, the positive
comparison is the composite
\[
 \begin{split}
 V_+=Q_0^R&\xrightarrow{q_{0,t_1}}Q_{t_1}^L
       \xrightarrow{T_{t_1}}Q_{t_1}^R
       \xrightarrow{q_{t_1,t_2}}\cdots\\
     &\hspace{3em}\xrightarrow{T_{t_r}}Q_{t_r}^R
       \xrightarrow{q_{t_r,T}}Q_T^L.
 \end{split}
\]
Every arrow is an isomorphism. In the absence of positive critical
values, the composite is simply $q_{0,T}$.

\medskip
\noindent\emph{Determinant factors.}
For $t>0$ the root-exchange integral is over the space with Lie algebra
\[
 \Lie(L_t/(L_t\cap R_t))
 =\bigoplus_{\substack{m<0\\j+tm=1}}\mathfrak k_{j,m}.
\]
Here $j=1+t|m|\ge2$, so no summand meets the radical
$\mathfrak k^f\subset\mathfrak k^h_{\le0}$.
By \eqref{wt:exchange-factor}, a weight $m<0$ increases the target
exponent by $-m$. Every pair $m<0,j\ge2$ crosses once, at
$t=(j-1)/|m|$. Thus the total increase along the positive deformation is
\begin{equation}\label{wt:shift-bound}
 d_+=\sum_{\substack{m<0\\j\ge2}}|m|n_{j,m}=b.
\end{equation}
At a simultaneous crossing the determinant is taken on the direct
sum of all crossing spaces. The $a$-equivariant quotient maps
imposing the positive radical relations preserve the characters.
The separate contribution of the initial exchange at $t=0$ is
given by \eqref{wt:initial-lines}.

\medskip
\noindent\emph{Eigenlines at the two Jacquet endpoints.}
Let $P_a=M_aN_a$ be the rational parabolic defined by $a$, with
$M_a=C_{\mathbf K}(a)(F)$ and
$\mathfrak n_a=\bigoplus_{m>0,j}\mathfrak k_{j,m}$.
Choose integral $T$ so large that $j+Tm>1$ for every $m>0$ and
$j+Tm<1$ for every $m<0$. The endpoint polarization is
\[
 \mathfrak l_T=\mathfrak r_T
 =\mathfrak n_a\oplus\ell_0
          \oplus(\mathfrak k^h_{\ge2}\cap\mathfrak k^Z_0).
\]
Its character is trivial on $N_a$, since $f$ has $a$-weight zero.
Taking coinvariants in stages gives, with ordinary actions,
\[
 Q_T^+=(\pi_{N_a})_{U_0,\psi_f},\qquad
 U_0=\exp\bigl(\ell_0\oplus
       (\mathfrak k^h_{\ge2}\cap\mathfrak k^Z_0)\bigr)\subset M_a.
\]
The positive composite $C_+:V_+\to Q_T^+$ is an isomorphism and
\[
 C_+ A_+(z)=|z|^{-b}A_{Q_T^+}(z)C_+.
\]
In particular $Q_T^+\ne0$. The image of $a$ lies in the split center
of $M_a$, so Lemma~\ref{wt:jacquet-eigenline} supplies an eigenline
in $Q_T^+$. We pull this line back by $C_+^{-1}$ to $V_+$ and then by
$T_0^{-1}$ to $V_-$. By the covariance of the maps, the resulting
lines are nonzero eigenlines with absolute characters $|z|^{\varepsilon_+}$ and
$|z|^{\varepsilon_-}$ satisfying \eqref{wt:initial-lines}. Here we use
that smooth characters of $F^\times$ are unitary on compact units.
The positive endpoint line has ordinary exponent
$\varepsilon_++b$.

The same construction for $a^{-1}$ starts from this line in $V_-$
and carries it to the opposite endpoint
$Q_T^-=(\pi_{N_a^-})_{U_0,\psi_f}$, where $P_a^-=M_aN_a^-$ is
opposite to $P_a$. For $a^{-1}$ the starting exponent is
$-\varepsilon_-$, and the deformation adds $b$ by
\eqref{wt:weight-symmetry}. The endpoint exponent is therefore
$-\varepsilon_-+b$. By Lemma~\ref{wt:jacquet-eigenline}, both
endpoint characters are restrictions of ordinary Jacquet exponents.

\medskip
\noindent\emph{Tempered exponents.}
Choose a maximal $F$-split torus $A_0$ of $\mathbf K$ containing
$A_{M_a}$, the split center of the algebraic Levi. Since $A_0$
centralizes $a$, it lies in $C_{\mathbf K}(a)$, so both $P_a$ and
$P_a^-$ are semi-standard with respect to $A_0$. For any
semi-standard $P=MN$, let $\Sigma(P)$ be the $A_M$-roots on $\Lie N$
and $\Delta(P)$ the simple roots.
The weak contracting cone is
\[
 C_P=\{m\in A_M(F): |\alpha(m)|_F\le1\text{ for all }\alpha\in\Sigma(P)\}.
\]
The strict inequalities give contraction of $N$ by the powers of $m$.
We use the normalized Jacquet action
\begin{equation}\label{wt:jacquet-normalization}
 r_P(\pi)=\delta_P^{-1/2}\pi_N,\qquad
 \delta_P(m)=|\det(\Ad(m)|_{\Lie N})|_F.
\end{equation}
Casselman's temperedness criterion in Waldspurger's formulation
\cite[\S I.1, \S I.3, and Proposition~III.2.2]{Waldspurger} says
that $\pi$ is tempered if and only if for every semi-standard $P$
and every exponent $\eta$ of $r_P(\pi)$ there are $c_\alpha\ge0$
such that
\[
 |\eta(m)|=\prod_{\alpha\in\Delta(P)}|\alpha(m)|_F^{c_\alpha}
 \qquad(m\in A_M(F)).
\]
In particular $|\eta(m)|\le1$ on $C_P$.

The exponent of the square-root modulus of $P_a$ on $a(z)$ is
\begin{equation}\label{wt:half-modulus}
 \delta_a=\frac12\sum_{m>0,j}m n_{j,m}=b+s+D_0.
\end{equation}
For the last equality, pair $j$ and $-j$ using \eqref{wt:weight-symmetry} and
keep the contribution from $j=0$ separate. For $|z|_F<1$, $a(z)$ belongs to the strict
contracting cone for $P_a$ by the positive $a$-weights on $\Lie N_a$.
By Lemma~\ref{wt:jacquet-eigenline}, the endpoint character, after
multiplication by $\delta_{P_a}^{-1/2}$, is a restriction of an
exponent of $r_{P_a}(\pi)$. The criterion gives
\[
 |z|^{\varepsilon_++b-\delta_a}\le1,
 \qquad \varepsilon_++b-\delta_a\ge0.
\]
Together with \eqref{wt:half-modulus} this is
\begin{equation}\label{wt:positive-inequality}
 \varepsilon_+\ge s+D_0.
\end{equation}
For the opposite deformation, $a^{-1}(z)$ is in the strict contracting cone
for $P_a^-$ for the same range of $z$. The square-root modulus
of $P_a^-$ on $a^{-1}(z)$ again has exponent $b+s+D_0$.
Applying the criterion to $r_{P_a^-}(\pi)$ and the linked line gives
\begin{equation}\label{wt:negative-inequality}
 -\varepsilon_-\ge s+D_0.
\end{equation}
Any central component of $a$ acts by a unitary character.
Combining the two inequalities with \eqref{wt:initial-lines} yields
\[
 s=\varepsilon_+-\varepsilon_-\ge2s+2D_0,
 \qquad s+2D_0\le0.
\]
Since $a$ is noncentral, there is a nonzero positive $a$-weight space in
$\mathfrak k$. In this $\mathfrak{sl}_2$-module an even
highest-weight summand contains an $h$-weight zero vector and an
odd one contains an $h$-weight one vector. Hence
\[
 s+2D_0=\sum_{m>0}m(n_{1,m}+n_{0,m})>0,
\]
contradicting the tempered inequalities. Thus $Kf$ is
$F$-distinguished.
\end{proof}

\begin{remark}\label{wt:even-and-primes}
For an even grading, $s=0$ and the neutral polarizations coincide.
For noncentral $a$ the inequalities become $\varepsilon\ge D_0$
and $-\varepsilon\ge D_0>0$. In a non-even grading the initial
exchange contributes $s$. For $f=0$ the zero triple gives $s=b=0$
and $L_t=R_t$ throughout, so each change of polarization is the
identity. The Jacquet argument applies whenever a noncentral
rational cocharacter exists.

The exponential and Baker--Campbell--Hausdorff expressions are
finite polynomials over $F$. The comparison and exponent results
apply to all finite extensions of $\mathbb Q_p$, including residue
characteristics two and three.
\end{remark}

\noindent\emph{A critical-crossing example.}
We use the matrix data of \cite[Example~4.24]{GGS}, with $\SL_4$
in place of $\operatorname{GL}_4$ and with $Z$ halved. Take
$f=E_{21}+E_{43}$,
$h=\operatorname{diag}(1,-1,1,-1)$, and
$a(z)=\operatorname{diag}(z,z,z^{-1},z^{-1})$.
The positive weight $m=2$ has multiplicities
$n_{2,2}=1$, $n_{0,2}=2$, $n_{-2,2}=1$, giving
$(s,b,D_0,\delta_a)=(0,2,2,4)$.
At $t=1/2$, the integrated negative direction is $E_{32}$.
The positive $a$-weight part of the degree-one space is
$\operatorname{span}(E_{13},E_{24})$. Its intersection with the
radical of $\omega_f$ on $\mathfrak w_{1/2}$ is $F(E_{13}+E_{24})$. Taking coinvariants imposes the relation from this radical
direction without shifting the exponent. Integration over $E_{32}$
contributes $2$ to the exponent. At $t=3/2$, $E_{23}$ enters through a second radical
quotient, leaving the total $d_+=2=b$.

\subsection{Finiteness of maximal Whittaker quotients}

\begin{lemma}\label{wt:maximal-finiteness}
If $\pi$ is irreducible smooth admissible and
$Kf\in\operatorname{WS}(\pi)$, every neutral polarized quotient at
$f$ is nonzero and finite dimensional.
\end{lemma}

\begin{proof}
For $f\ne0$, the quotient $\pi_{\exp(\mathfrak k^h_{\ge2}),\psi_f}$
is the oscillator representation tensored with its multiplicity
space
\cite[\S I.7]{MoeglinWaldspurger}, \cite[\S5, Definition~1]{Varma}.
The oscillator has one-dimensional coinvariants along the chosen
Lagrangian in its Schr\"odinger model, so the ordinary polarized
quotient has the dimension of that multiplicity space.

The theorem of M\oe glin--Waldspurger for odd residue characteristic
\cite[Theorem~I.16 and Corollary~I.17]{MoeglinWaldspurger} and
Varma's extension to residue characteristic two
\cite[Theorem~1(i)--(ii)]{Varma} identify the maximal rational
orbits in the support of degenerate models with the maximal rational
orbits having nonzero local character coefficients. Both sources
order the orbits by inclusion of closures in the local topology
of the rational Lie algebra
\cite[p.~428]{MoeglinWaldspurger}, \cite[p.~1028]{Varma}.
At each such orbit the dimension for every compatible cocharacter
is the corresponding coefficient with the measures of those sources.
Allowing all compatible cocharacters gives the same support as
using neutral ones. A neutral cocharacter is allowed at every $f$, and
the general comparison construction exhibits each degenerate quotient
as a quotient of a compatible neutral one
\cite[Lemma~4.1 and Proposition~4.11]{GGS}. Hence $Kf$ is maximal
in the support to which the character theorem applies.

For $f=0$, choose a minimal rational parabolic $P_0=M_0N_0$.
Lemma~\ref{wt:comparison} identifies the neutral quotient $\pi$
with its ordinary Jacquet module $\pi_{N_0}$. The latter has finite
length, and $M_0$ is compact modulo its center. An irreducible
admissible representation of $M_0$ is finite dimensional because
its center acts by a character and compact representatives modulo
the center give a finite-dimensional orbit span of a smooth vector.
Finite length then gives the result. If $P_0=K$, the same argument
applies directly.
\end{proof}

\section{The Albert similitude group and its symmetric structure}
\label{ti:section}

The inducing Levi in Theorem~\ref{intro:vanishing} is the ambient
group of Theorem~\ref{intro:ge6}. We describe this group using the
split Albert algebra: its cubic norm determines the inducing
character, while the trace pairing gives the involution with connected
fixed group $F_4$.

Write $\mathbb O$ for
the split octonion algebra, $J=\operatorname{Herm}_3(\mathbb O)$
for the split Albert algebra, and $N$ for its cubic norm.
The norm-isometry group $\mathbf E=\operatorname{Isom}(J,N)$ is
split simply connected of type $E_6$. The stabilizer of $1_J$
in $\mathbf E$ is $\mathbf F_4=\operatorname{Aut}(J)$
\cite[Propositions~2.1 and~2.4]{Alsaody}.

\subsection{The cubic-norm similitude group}

Write $\rho:\mathbf E\to\GL(J)$ for the action of $\mathbf E$ on $J$.
Choose the Bourbaki labeling for which its highest weight is
$\varpi_1$, and let
\[
 z_J:\mu_3\longrightarrow Z(\mathbf E)
 \quad\text{be determined by}\quad
 \rho(z_J(\zeta))=\zeta\operatorname{Id}_J.
\]
This is an identification of group schemes over $F$; it does not
require $F$ to contain a primitive cube root of unity. Define
\begin{equation}\label{ti:mu3-kernel}
 \Delta\mu_3=\{(z_J(\zeta),\zeta^{-1}):\zeta\in\mu_3\}
             \subset\mathbf E\times\mathbb G_m.
\end{equation}
Multiplication $ (g,t)\mapsto t\rho(g)$ induces
\begin{equation}\label{ti:albert-ge6}
 \frac{\mathbf E\times\mathbb G_m}{\Delta\mu_3}
 \ \simeq\ \operatorname{Sim}(J,N),\qquad
 \nu([g,t])=t^3,\qquad\ker\nu=\mathbf E.
\end{equation}
The kernel of multiplication is~\eqref{ti:mu3-kernel}. Over an
algebraic closure one can rescale a norm similarity to a norm
isometry by choosing a cube root of the inverse multiplier.
Thus the homomorphism of algebraic groups is surjective.
The identification with the structure group is recorded in
\cite[Remark~2.2]{Alsaody}.

To compute the lattices of the quotient, let $P$ and $Q^\vee$
be the weight and coroot lattices of $E_6$, and put
\[
 \eta=3\varpi_1^\vee
       =(4,3,5,6,4,2)\in Q^\vee.
\]
One has $z_J(\zeta)=\eta(\zeta)$: roots have pairings divisible
by three with $\eta$, while
$\langle\varpi_1,\eta\rangle=4\equiv1\pmod3$.
For a maximal torus $\mathbf T$ of the group in
\eqref{ti:albert-ge6}, its character and cocharacter lattices,
viewed in the rational vector spaces of the central cover, are
\begin{align}
 X^*(\mathbf T)
  &=\{(\chi,k)\in P\oplus\mathbb Z:
                   \langle\chi,\eta\rangle-k\in3\mathbb Z\},
                       \label{ti:characters}\\
 X_*(\mathbf T)
  &=(Q^\vee\oplus\mathbb Z)
          +\mathbb Z(\eta/3,-1/3).
                       \label{ti:cocharacters}
\end{align}
The first lattice is the annihilator of
\eqref{ti:mu3-kernel}, and the second is its integral dual.
The character $\nu$ is $(0,3)$ and the central cocharacter
$t\mapsto[1,t]$ is $(0,1)$. Both are primitive in their respective
lattices, and their pairing is three.

The group in~\eqref{ti:albert-ge6} can be identified with the
node-seven Levi $\mathbf M$ of split $E_7^{\mathrm{ad}}$. In the root convention of
Section~\ref{p:groups}, the adjoint action of $\mathbf M$ on the
abelian radical $\mathfrak n_7$ restricts to the $27$-dimensional
representation of highest weight $\varpi_1$ on its derived group,
and $\lambda(t)=\omega_7^\vee(t)$ acts by the scalar $t$.
The kernel is central, and the scalar character is faithful
on $Z(\mathbf M)$, so the action is faithful. It identifies
$\mathfrak n_7$ with $J$ and $\mathbf M$ with the group in
\eqref{ti:albert-ge6}. Equivalently, the central product and
lattice calculation in Proposition~\ref{p:actual-groups}
give the same split root datum. Under this identification,
\begin{equation}\label{ti:actual-character}
        \nu=f=2\omega_7,\qquad
        \nu(\lambda(t))=t^3.
\end{equation}
We denote this group by $\mathrm{GE}_6$.

To describe the quotients on $F$-points, write $M=\mathbf M(F)$,
$E=\mathbf E(F)$, and $Z=Z(\mathbf M)(F)=\lambda(F^\times)$.
The simply connected local cohomology theorem gives
$H^1(F,\mathbf E)=1$, so
\begin{equation}\label{ti:rational-quotients}
 M/E\xrightarrow[\nu]{\ \sim\ }F^\times,
 \qquad M/(EZ)\simeq F^\times/(F^\times)^3.
\end{equation}
The second quotient is finite. The valuation contributes a factor
of order three, and cubing on the compact unit group has open
image by the local inverse function theorem.
The finite-index transfer argument for the $F_4$-period is given
in Proposition~\ref{cf:transfer}.

\subsection{The trace-dual involution}

The trace pairing $T(x,y)=\operatorname{Tr}(x\circ y)$ on $J$
defines an $F$-rational involution of $\mathbf M$ by
\begin{equation}\label{ti:ge6-involution}
                 \vartheta(g)=(g^*)^{-1},
\end{equation}
where $g^*$ is the adjoint for $T$. Indeed, differentiating the
cubic norm identity gives
\[
 (gx)^\#=\nu(g)(g^*)^{-1}x^\#.
\]
The identities $N(x^\#)=N(x)^2$ and $(x^\#)^\#=N(x)x$
show that $x\mapsto x^\#$ is dominant and that
$N(\vartheta(g)y)=\nu(g)^{-1}N(y)$. Thus
\eqref{ti:ge6-involution} preserves the norm-similitude group
and inverts its multiplier. We call this the trace-dual
involution, the outer automorphism described in
\cite[\S6.5]{BGS}.

Put $L_x(y)=x\circ y$. The structure-algebra decomposition
\[
 \operatorname{Lie}(\mathbf M)
     =\operatorname{Der}(J)\oplus\{L_x:x\in J\}
\]
is compatible with trace adjoints: $D^*=-D$ for a derivation
and $L_x^*=L_x$. Thus $d\vartheta(A)=-A^*$ has fixed Lie
algebra $\operatorname{Der}(J)=\operatorname{Lie}(\mathbf F_4)$.
Every element of $\mathbf F_4$ preserves the trace pairing,
so $\mathbf F_4\subseteq\mathbf M^\vartheta$. Since
$\mathbf F_4$ is connected, equality of these Lie algebras gives
\begin{equation}\label{ti:ge6-fixed}
                 (\mathbf M^\vartheta)^\circ=\mathbf F_4.
\end{equation}
Thus $(\mathrm{GE}_6,\mathbf F_4)$ is a symmetric pair with
the connected fixed subgroup. The scalar $-1$ is also fixed
and lies outside $\mathbf F_4$.

\section{The split EVII pair and its rational groups}
\label{p:groups}
\label{gd:groups}

We return to the pinned split adjoint group $\mathbf G$ of type $E_7$
introduced above. We express roots in the basis of simple roots
$\alpha_1,\ldots,\alpha_7$, and coroots in the corresponding basis of
simple coroots. Put
\begin{equation}\label{p:theta-def}
 \lambda=\omega_7^\vee,\qquad
 t_0=\lambda(-1),\qquad
 \theta=\operatorname{Int}(t_0),\qquad
 \tau(g)=\theta(g^{-1}).
\end{equation}
Let $\mathbf P_7=\mathbf M\mathbf N_7$ be the standard maximal
parabolic obtained by deleting node seven.  We write
\[
 \mathbf H=\mathbf G^\theta,\qquad
 \mathbf H_0=(\mathbf G^\theta)^\circ.
\]
We first identify $\mathbf H_0$ with the node-seven Levi and
construct a rational representative of the other component of
$\mathbf H$.

\begin{proposition}\label{p:actual-groups}
One has $\mathbf H_0=\mathbf M$.  Its derived subgroup is an
embedded split $E_6^{\rm sc}$, and its center is the split torus
$\lambda(\mathbb G_m)$.  Its primitive quotient character is
\begin{equation}\label{p:primitive-f}
 f=2\omega_7:\mathbf M\longrightarrow\mathbb G_m,
 \qquad f(\lambda(t))=t^3.
\end{equation}
There is an element $r\in H$ of order two such that
\begin{equation}\label{p:full-fixed}
 H=M\rtimes\langle r\rangle.
\end{equation}
Let $q:\widetilde{\mathbf G}\to\mathbf G$ be the simply
connected covering and put $\widetilde{\mathbf M}=q^{-1}(\mathbf M)$.
Then
\begin{equation}\label{p:cover-image}
 f(M)=F^\times,
 \qquad
 q(\widetilde{\mathbf M}(F))
   =\{m\in M:f(m)\in F^{\times2}\}.
\end{equation}
In particular, $q(\widetilde{\mathbf M}(F))$ is a proper subgroup
of $H_0=M$.
\end{proposition}

\begin{proof}
The pairing $\langle\alpha,\lambda\rangle$ is the coefficient of
$\alpha_7$ in $\alpha$. Since node seven is cominuscule, this
coefficient is $0$ or $\pm1$. The fixed root spaces are precisely those
of the node-seven Levi, so $\mathbf H_0=\mathbf M$.

To describe the center and the quotient character, we work first in
the simply connected cover. In simple-coroot coordinates put
\begin{equation}\label{p:kappa}
 \kappa=2\omega_7^\vee=(2,3,4,6,5,4,3),
 \qquad z=\kappa(-1).
\end{equation}
The Cartan matrix has determinant two and satisfies
$\langle\alpha_j,\kappa\rangle=2\delta_{j7}$.
Thus $\ker q=\langle z\rangle$.  The involution lifts to
$\widetilde{\mathbf G}$; over $\overline F$ it is conjugation by
$\kappa(i)$, where $i^2=-1$. Its fixed group is the standard
Levi $\widetilde{\mathbf M}$. Connectedness of this centralizer follows
from Steinberg's theorem \cite[Theorem~8.1]{SteinbergEndo}. See also
\cite[Remark~2.10]{Steinberg}.

The derived subgroup of $\widetilde{\mathbf M}$ is simply connected
of type $E_6$, and its quotient character is $\omega_7$.
Since $\omega_7(z)=-1$, the central kernel misses the derived
subgroup.  Hence $\mathbf M_{\rm der}$ is itself $E_6^{\rm sc}$.
The character lattice of $\mathbf M$ consists of the characters of
$\widetilde{\mathbf M}$ trivial on $z$, and is therefore
$\mathbb Z(2\omega_7)$.  This proves that the character in
\eqref{p:primitive-f} is primitive. The pairing
$\langle2\omega_7,\lambda\rangle=3$ gives its restriction
to the center.

Consider the strongly orthogonal roots
\begin{equation}\label{p:strong-roots}
 \beta_1=(2,2,3,4,3,2,1),\qquad
 \beta_2=(0,1,1,2,2,2,1),\qquad
 \beta_3=\alpha_7.
\end{equation}
Their coroot sum is $\kappa$, and $\beta_1+\beta_2+\beta_3=f$.  In each of the three commuting
root $\mathrm{SL}_2$ groups, choose
\[
 c_j=\begin{pmatrix}1&-1/2\\1&1/2\end{pmatrix},
 \qquad c=c_1c_2c_3\in\widetilde{\mathbf G}(F).
\]
The matrices belong to $\mathrm{SL}_2(F)$, also when $2$ is not a unit
in $F$, since the field has characteristic zero. The identity
\[
 \begin{pmatrix}1&-1/2\\1&1/2\end{pmatrix}
 \begin{pmatrix}i&0\\0&-i\end{pmatrix}
 \begin{pmatrix}1&-1/2\\1&1/2\end{pmatrix}^{-1}
 =\begin{pmatrix}0&i\\i&0\end{pmatrix}
\]
shows that $\widetilde r=c\kappa(i)c^{-1}$ satisfies
$\widetilde r^2=z$ and $\theta(\widetilde r)=z\widetilde r$.
Its image under the covering map is the rational element
\begin{equation}\label{p:r-element}
 r=q(c)t_0q(c)^{-1}.
\end{equation}
It has order two and does not belong to $\mathbf H_0$.
If $u$ is a geometric lift of any point of $\mathbf H$, then
$\theta(u)u^{-1}\in\{1,z\}$.
The locus with sign one is $\widetilde{\mathbf M}$, while the locus
with sign $z$ is $\widetilde r\widetilde{\mathbf M}$. Their images are
the two algebraic components of $\mathbf H$, with rational
representatives $1$ and $r$. This proves
\eqref{p:full-fixed}.

The exact sequence
\[
 1\longrightarrow\mathbf M_{\rm der}
 \longrightarrow\mathbf M\xrightarrow{f}\mathbb G_m
 \longrightarrow1
\]
and the local simply connected cohomology theorem \cite{GPrasad}
give $f(M)=F^\times$ and $H^1(F,\mathbf M)=1$.
Finally, take $m\in M$ and a geometric lift $u$. The descent
cocycle of this lift lies in $\langle z\rangle$ and is detected by
$\omega_7(u)$, whose square is $f(m)$.
The cocycle is trivial if and only if $f(m)$ is a square, which
gives~\eqref{p:cover-image}.
\end{proof}

There are therefore two natural subgroups of $M=\mathrm{GE}_6(F)$
that should be distinguished. The image of the simply connected cover
of $E_7$ is described by the square condition in~\eqref{p:cover-image},
while the product of the center and the derived group is described by
the cube condition in~\eqref{ti:rational-quotients}. The double coset
problem concerns the full group $M$.

\subsection{The three-dimensional involution-split torus}

Put
\begin{equation}\label{p:cartan-tori}
 \mathbf A_0=\prod_{j=1}^3\beta_j^\vee(\mathbb G_m),
 \qquad \mathbf A=c\mathbf A_0c^{-1}
       \subset\widetilde{\mathbf G}.
\end{equation}
The three coroot columns in~\eqref{p:strong-roots} have the minor
\[
 \det\begin{pmatrix}2&1&0\\3&1&0\\1&1&1\end{pmatrix}=-1
\]
in rows $2,3,7$.  Their product thus gives an injective parametrization of
$\mathbf A_0$ by $(\mathbb G_m)^3$.
The involution fixes the $D_4$ subgroup on nodes $2,3,4,5$
and inverts $\mathbf A$.
We write $a(t_1,t_2,t_3)$ for its elements.

We now restrict the roots of the pinned maximal torus to
$\mathbf A_0$.  The roots orthogonal to the three $\beta_j$
are precisely the $24$ roots of this $D_4$.  The other
restrictions are
\begin{equation}\label{p:restricted-roots}
 \pm2\varepsilon_i\quad\text{with multiplicity }1,
 \qquad
 \pm\varepsilon_i\pm\varepsilon_j
          \quad\text{with multiplicity }8\quad(i<j).
\end{equation}
These restrictions follow by pairing the roots with the three
coroots in~\eqref{p:strong-roots}; their multiplicities account for
$24+6+12\cdot8=126$ roots. Conjugating the pinned torus and its
root spaces by $c$ gives the same weights on
$\mathbf A=c\mathbf A_0c^{-1}$. Its centralizer has the fixed
$D_4$ subgroup as derived group and $\mathbf A$ as connected
center, so $\mathbf A$ is a maximal
$\theta$-split torus.

For an ordinary root of $\mathbf M$, its restriction to
$\mathbf A_0$ has coordinate sum zero, since
$\beta_1^\vee+\beta_2^\vee+\beta_3^\vee=2\lambda$.
The nonzero restrictions of these roots to $\mathbf A_0$ are
consequently
$\varepsilon_i-\varepsilon_j$, each of multiplicity eight.

To compute the sign triples in the fixed subgroup, let
$\mathbf D=\operatorname{Spin}_8$ be the $D_4$ subgroup above.
The centralizer of $\mathbf A_0$ in $\widetilde{\mathbf G}$ is
$\mathbf D\mathbf A_0$.
Its quotient characters $\omega_1,\omega_6,\omega_7$ restrict as
\begin{equation}\label{p:D4-signs}
 (t_1,t_2,t_3)\longmapsto
       (t_1^2,t_1^2t_2^2,t_1t_2t_3).
\end{equation}
It follows that $\mathbf D\cap\mathbf A_0$ consists of the
even sign triples.  After conjugation by $c$ the same description
holds for $\mathbf D\cap\mathbf A$, because $c$ centralizes
$\mathbf D$.  The remaining sign class is represented by $z$.

\section{Rational descent and the Gelfand--Kazhdan inequality}
\label{p:descent}

We begin with the distribution theorem for $H_0$. Descent uses the
stabilizer for the two-sided action as the group on the normal space.
In the adjoint group this stabilizer can be strictly smaller than
the centralizer of the symmetrized element. For an $F$-analytic space $X$, write
$\mathcal D'(X)$ for distributions on locally constant compactly
supported test functions.

\subsection{The graph stabilizer of a closed double orbit}

The group $\mathbf H_0\times\mathbf H_0$ acts on $\mathbf G$ by
$(a,b)g=agb^{-1}$.  Let $g\in G$ have closed orbit and put
\begin{equation}\label{p:exact-norm}
 x=g\theta(g)^{-1},\qquad
 X=\widetilde g\theta(\widetilde g)^{-1},
\end{equation}
where $\widetilde g$ is any geometric lift of $g$.
Since the index is finite, replacing $H_0\times H_0$ by
$H\times H$ does not affect closedness.  Hence $x$ is semisimple
by \cite[Proposition~7.2.1]{AG}.  The element $X$ is independent
of the lift and lies in $\widetilde{\mathbf G}(F)$: the central
cocycle of a geometric lift cancels in its norm because $\theta$
fixes $\ker q$.  Also $\theta(X)=X^{-1}$.

Define algebraic groups
\begin{equation}\label{p:graph-groups}
 \widetilde{\mathbf L}=C_{\widetilde{\mathbf G}}(X),\qquad
 \widetilde{\mathbf K}=C_{\widetilde{\mathbf M}}(X),\qquad
 \mathbf L=(\mathbf G_x)^\circ,\qquad
 \mathbf K_0=q(\widetilde{\mathbf K}).
\end{equation}
The semisimple centralizer $\widetilde{\mathbf L}$ is connected \cite[Theorem~8.1]{SteinbergEndo}, and its image is $\mathbf L$.

\begin{lemma}\label{p:graph-stabilizer}
Projection to the first factor identifies the stabilizer of $g$
in $\mathbf H_0\times\mathbf H_0$ with
\[
 \mathbf H_0\cap g\mathbf H_0g^{-1}=\mathbf K_0.
\]
\end{lemma}

\begin{proof}
Every geometric lift of an element of $\mathbf H_0$ belongs
to $\widetilde{\mathbf M}$ and is fixed by $\theta$.
For such a lift $u$, the conjugate $\widetilde g^{-1}u\widetilde g$
is fixed by $\theta$ if and only if $uX=Xu$, the defining
condition for $\widetilde{\mathbf K}$. Taking the algebraic image
gives the equality over $F$ and hence on $F$-points.
\end{proof}

A geometric lift of an element centralizing $x$ may send $X$
to $zX$. For the graph stabilizer, however, the lift must
centralize $X$ itself.

\subsection{The rational forms of the descendants}

Since $q$ is a central isogeny and $q(X)=x$ is semisimple, $X$
is semisimple. It belongs to the symmetrization image in
$\widetilde{\mathbf G}$. Richardson's theorem gives a conjugate
in the maximal $\theta$-split torus $\mathbf A$ by an element of
the connected fixed group $\widetilde{\mathbf M}(\overline F)$
\cite[Theorem~7.5]{RichardsonInvolutions}. These geometric coordinates allow us to describe the graph group
before determining its form over $F$.

For $X=a(t_1,t_2,t_3)$, the centralizer roots are precisely the roots
whose restrictions in~\eqref{p:restricted-roots} take value one.  The long-root
condition is $t_i^2=1$, and the short-root conditions are
$t_i=t_j$ or $t_i=t_j^{-1}$.  Grouping the coordinates into
inverse classes, with $1$ and $-1$ retained separately, gives
Table~\ref{p:descendant-table}.  Simultaneously changing all
three signs changes $X$ by $z$ and leaves its centralizer
unchanged.  Distinct letters in the table denote distinct
nonspecial inverse classes.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}c c c r r@{}}
\toprule
$(t_1,t_2,t_3)$ & derived type of $\widetilde{\mathbf L}$ &
$(\mathbf K_0)_{\rm der,\overline F}$ & $\dim(\mathbf K_0)_{\rm ab}$ &
$\dim[\mathfrak l,\mathfrak l]^{-\theta}$\\
\midrule
$(a,b,c)$ & $D_4$ & $\operatorname{Spin}_8$ & 0 & 0\\
$(1,a,b)$ & $D_4+A_1$ & $\operatorname{Spin}_8$ & 1 & 2\\
$(a,a,b)$ & $D_5$ & $\operatorname{Spin}_9$ & 0 & 9\\
$(1,a,a)$ & $D_5+A_1$ & $\operatorname{Spin}_9$ & 1 & 11\\
$(1,1,a)$ & $D_6$ & $\operatorname{Spin}_{10}$ & 1 & 20\\
$(a,a,a)$ & $E_6$ & $F_4$ & 0 & 26\\
$(1,-1,a)$ & $D_4+A_1^2$ & $\operatorname{Spin}_8$ & 2 & 4\\
$(1,1,-1)$ & $D_6+A_1$ & $\operatorname{Spin}_{10}$ & 2 & 22\\
$(1,1,1)$ & $E_7$ & $E_6^{\rm sc}$ & 1 & 54\\
\bottomrule
\end{tabular}
\caption{EVII descendants by inverse classes of the three coordinates.
The last column gives the dimension of the odd space in the derived Lie algebra.}
\label{p:descendant-table}
\end{table}

The fixed groups in the table can be seen as follows.  A doubled
nonspecial inverse class adds one of the three eight-dimensional
triality modules to the fixed $D_4$, giving $B_4$.  Equal special
classes give the $D_5$ roots orthogonal to the remaining root
$\mathrm{SL}_2$, together with the indicated fixed central torus.
All three triality modules give $F_4$ in the $E_6$ row.
The $D_4$ subgroup is the embedded $\operatorname{Spin}_8$.
A nontrivial central quotient of $\operatorname{Spin}_9$ or
$\operatorname{Spin}_{10}$ would kill its embedded central $-1$,
which survives in $\widetilde{\mathbf M}$. Thus the derived fixed
groups in the table are simply connected. The $E_6$ in the last
row is the derived subgroup of the original Levi.

The derived types in the table refer to root systems; for the
group structures and central identifications we use
\eqref{p:graph-groups}.

\begin{lemma}\label{p:graph-h1}
For every rational semisimple norm $X$ in~\eqref{p:exact-norm},
the graph group $\mathbf K_0$ is connected, its derived group is
simply connected, and its abelianization is a split torus.  In
particular,
\begin{equation}\label{p:K0-h1}
 H^1(F,\mathbf K_0)=1.
\end{equation}
\end{lemma}

\begin{proof}
Apply Vust's component formula \cite[Proposition~7]{Vust}
to the connected group $\widetilde{\mathbf L}$ and its maximal
$\theta$-split torus $\mathbf A$.  It gives
\[
 \widetilde{\mathbf K}
   =\widetilde{\mathbf K}^{\circ}
                  (\mathbf A\cap\widetilde{\mathbf K}).
\]
The second factor consists of sign triples.  By
\eqref{p:D4-signs}, its even sign triples lie in $\mathbf D$.
Hence
\begin{equation}\label{p:fixed-components}
 \widetilde{\mathbf K}
   =\widetilde{\mathbf K}^{\circ}\langle z\rangle.
\end{equation}
Its image $\mathbf K_0$ is connected.  The character $\omega_7$
is trivial on every derived group and has value $-1$ on $z$.
The quotient therefore kills no element of the derived fixed
groups identified in Table~\ref{p:descendant-table}.

It remains to determine the Galois action on the abelianization.
In each rank-one case, a special coordinate supplies a torus
$\mathbf S_j=\beta_j^\vee(\mathbb G_m)$ in the connected fixed
group. The rational character $f=2\omega_7$ of $\mathbf M$ restricts
to $t^2$ on this torus. It gives a nonzero Galois-fixed element
in the rank-one character lattice, forcing the Galois action
to be trivial.

For the rank-two case $(1,1,-1)$, the reference element is rational.
Its stabilizer is generated by its identity component and $z$
by~\eqref{p:fixed-components}. All three coordinates are special,
so $z=\beta_1^\vee(-1)\beta_2^\vee(-1)\beta_3^\vee(-1)$ lies in
the torus $\mathbf S_1\mathbf S_2\mathbf S_3$ of the identity
component. The stabilizer is therefore connected.

For any rational form, a geometric conjugating element defines a
descent cocycle in this stabilizer. Inner automorphisms act
trivially on its abelianization, so the abelianization remains
split.

For $(1,-1,a)$, $a\ne\pm1$, the reference connected fixed
group is generated by $\mathbf D,\mathbf S_1,\mathbf S_2$,
independently of $a$.  The product $\mathbf S_1\mathbf S_2$
maps isogenously onto its abelianization.  A descent element
takes $(1,-1,\gamma(a))$ to $(1,-1,a)$.  By the conjugacy of
maximal involution-split tori under the connected fixed group
\cite[corollary to Proposition~5]{Vust}, we may multiply it by
an element of the connected fixed centralizer so that it
normalizes $\mathbf A$.  Such a correction acts trivially on
the abelianization.

The remaining action on $\mathbf A$ is a signed permutation.
The three-coordinate parametrization is injective. Preserving
$X$ fixes the positions of $1$ and $-1$ individually and
leaves only coordinate inversions. These have representatives
$\beta_j^\vee(i)$ in the original fixed torus, and these
representatives commute with $\mathbf S_1\mathbf S_2$.
The discrepancy between them and the descent element belongs
to $\mathbf D\langle z\rangle$, which also acts trivially
on the abelianization.  Thus its whole character lattice has
trivial Galois action.

This proves that the abelianization is split in every case, while
the derived group is simply connected for every rational form. The derived-group exact
sequence, the local simply connected $H^1$ theorem \cite{GPrasad},
and Hilbert 90 give~\eqref{p:K0-h1}.
\end{proof}

\subsection{Stability of closed rational double cosets for \texorpdfstring{$H_0$}{H0}}

We use a cohomological argument for orbit stability, as in
Carmeli's method for classical symmetric pairs \cite[\S4]{Carmeli}.

\begin{proposition}\label{p:connected-goodness}
Every closed $H_0\times H_0$ orbit in $G$ is fixed by $\tau$.
More precisely, for $g,x$ as in~\eqref{p:exact-norm}, there
is $m\in L$ such that
\begin{equation}\label{p:normal-representative}
 m\theta(m)^{-1}=x,\qquad g^{-1}m\in H_0.
\end{equation}
\end{proposition}

\begin{proof}
Let $\mathbf K=\mathbf L^\theta$.
The kernel of its component map to $\mathbf H/\mathbf H_0$
is exactly $\mathbf K_0$, by the graph calculation on geometric
lifts.  The component map is also surjective: in coordinates with
$X\in\mathbf A$, the element $r$ belongs to $q(\mathbf A)$,
centralizes $x$, and is outside $\mathbf H_0$.
Thus
\[
 \mathbf K/\mathbf K_0\simeq\mathbf H/\mathbf H_0.
\]
The nonidentity component is a $\mathbf K_0$-torsor defined
over $F$, and therefore has a rational point by Lemma~\ref{p:graph-h1}.  Moreover
\begin{equation}\label{p:cohom-kernel}
 \ker\bigl(H^1(F,\mathbf K)\longrightarrow H^1(F,\mathbf H)\bigr)=1.
\end{equation}
Indeed a class in this kernel has trivial image in the component
group and comes from $H^1(F,\mathbf K_0)=1$.

The variety
\[
 \{m\in\mathbf L:m\theta(m)^{-1}=x\}
\]
is a right $\mathbf K$-torsor.  It is geometrically nonempty, as one sees by conjugating $X$ into
$\mathbf A$ and taking a square root in the torus.  Its extension of structure group to $\mathbf H$ is
the torsor $g\mathbf H$, which is rationally trivial.
Equation~\eqref{p:cohom-kernel} therefore gives a rational
solution $m\in L$.

Put
\[
 h_1=g^{-1}m,\qquad h_2=g^{-1}m^{-1}x.
\]
Direct multiplication shows that $h_1,h_2\in H$ and
$\tau(g)=h_1gh_2$.  These factors have the same component.
To see this on the covering group, write
\[
 \widetilde m\theta(\widetilde m)^{-1}=\epsilon X,
 \qquad \epsilon\in\{1,z\}.
\]
The geometric lifts of both $h_1$ and $h_2$ have
$\theta$-sign $\epsilon$.  Multiplying $m$ on the right by
a rational point of the nonidentity component of $\mathbf K$
preserves its norm and changes both signs.  We may therefore
choose $m$ with $h_1,h_2\in H_0$.  This gives
\eqref{p:normal-representative} and the asserted orbit symmetry.
\end{proof}

\subsection{The action on the normal space}

Choose the representative $m$ in
Proposition~\ref{p:connected-goodness} and write
$\mathfrak l=\operatorname{Lie}(\mathbf L)$.
Since $m$ centralizes $x$, it is a normal element:
$m$ commutes with $\tau(m)$.
Put
\begin{equation}\label{p:normal-h}
 h=m^{-1}\tau(m)=m^{-2}x,
 \qquad \widehat\tau=(h^{-1},1)\tau.
\end{equation}
Then $\widehat\tau$ fixes $m$.

\begin{lemma}\label{p:normal-action}
The element $h$ belongs to $K_0$.  The normal representation
at $m$ for the $H_0\times H_0$ action identifies with
\[
 \mathfrak p=\mathfrak l^{-\theta}
\]
under the adjoint action of $K_0$.  In this identification,
\begin{equation}\label{p:normal-eta}
 \eta:=d\widehat\tau_m|_{\mathfrak p}
       =\operatorname{Ad}(m)|_{\mathfrak p},\qquad
 \eta^2=\operatorname{Ad}(h^{-1})|_{\mathfrak p}.
\end{equation}
The map $\eta$ fixes $\mathfrak z(\mathfrak l)^{-\theta}$
pointwise.
\end{lemma}

\begin{proof}
A geometric lift of $h$ is $\widetilde m^{-2}X$.
The lift $\widetilde m$ centralizes $X$, and
$\theta(\widetilde m)=\epsilon X^{-1}\widetilde m$ with
$\epsilon^2=1$.  Consequently
\[
 \theta(\widetilde m^{-2}X)
  =(\epsilon X^{-1}\widetilde m)^{-2}X^{-1}
  =\widetilde m^{-2}X.
\]
This lift is fixed by $\theta$ and centralizes $X$, proving
$h\in K_0$.

We right-trivialize $T_m\mathbf G$ using tangent vectors
$\exp(tv)m$.  The Killing form identifies the normal space
with
\[
 \mathfrak p_G\cap\operatorname{Ad}(m)\mathfrak p_G,
 \qquad \mathfrak p_G=\mathfrak g^{-\theta}.
\]
For $v\in\mathfrak p_G$, the condition
$\operatorname{Ad}(m^{-1})v\in\mathfrak p_G$ is equivalent
to $\operatorname{Ad}(x)v=v$, using
$\theta(m)=x^{-1}m$.  Thus the intersection is
$\mathfrak l^{-\theta}$.  The graph stabilizer acts there
through its first projection, hence by the stated adjoint action.

Differentiating~\eqref{p:normal-h} in the same trivialization
gives
$d\widehat\tau_m=-\operatorname{Ad}(m)\theta$.
On the odd space this is $\operatorname{Ad}(m)$.
Since $m^2=xh^{-1}$ and $x$ centralizes $\mathfrak l$,
its square is the action of $h^{-1}$.  Finally, inner
automorphisms of $\mathbf L$ fix its Lie algebra center.
\end{proof}

For a reductive group $\mathbf K$ acting on a vector space $W$,
write
\[
 Q_{\mathbf K}(W)=W/W^{\mathbf K},\qquad
 \Gamma_{\mathbf K}(W)=\{w:0\in\overline{\mathbf K w}\},
 \qquad
 R_{\mathbf K}(W)=Q_{\mathbf K}(W)\setminus\Gamma_{\mathbf K}(W),
\]
where the nullcone is viewed in the quotient by the fixed space.
The canonical invariant complement will be understood.
In the present situation
\begin{equation}\label{p:normal-quotient}
 \mathfrak p^{\mathbf K_0}=\mathfrak z(\mathfrak l)^{-\theta},
 \qquad
 Q_{\mathbf K_0}(\mathfrak p)
        =[\mathfrak l,\mathfrak l]^{-\theta}=:V.
\end{equation}
An odd element of the semisimple derived Lie algebra that
commutes with the fixed Lie algebra also commutes with the
odd Lie algebra, by invariance and nondegeneracy of the Killing
form. It is therefore central in the derived Lie algebra, hence zero.

Adjoining $\eta$ preserves the fixed space by
Lemma~\ref{p:normal-action}. It also preserves the nullcone.
An orbit for the extension is a finite union of translates of a
$\mathbf K_0$-orbit by operators fixing zero. Its closure contains
zero exactly when the closure of the original orbit does.
Thus $Q$, $\Gamma$, and $R$ apply to both actions.

\subsection{A trace criterion for the connected normal action}

We now apply the homogeneity argument to the connected graph group.
The calculation amounts to comparing two characters on the
stabilizer of each nilpotent orbit in the normal space.

\begin{lemma}\label{p:connected-trace}
Let $\mathbf L$ be a connected reductive $F$-group with
involution $\theta$ and put $\mathbf K_0=(\mathbf L^\theta)^\circ$.
Suppose that the invariant subspace of
$\mathfrak p=\mathfrak l^{-\theta}$ is its central odd subspace.
Set $V=[\mathfrak l,\mathfrak l]^{-\theta}$.
If every rational normal triple $(e,d,f)$ with $e\in V(F)$
nilpotent satisfies
\begin{equation}\label{p:trace-neq}
 \operatorname{tr}(\operatorname{ad}d\mid\mathfrak k^e)
                \ne\dim V,
\end{equation}
then the action of $\mathbf K_0$ on $\mathfrak p$ is special
and therefore weakly linearly tame in the sense of
\cite[Definitions~6.0.4 and~6.0.6]{AG}.
\end{lemma}

\begin{proof}
Use the invariant nondegenerate form on $V$ induced by the
Killing form.  Its quadratic form vanishes on the nullcone,
which is the nilpotent cone in $V$.
Suppose that an invariant distribution $T$ and its Fourier
transform are both supported in this cone.  The nonarchimedean
homogeneity theorem \cite[Theorem~5.1.5]{AG} gives, for inverse
scalar multiplication, a homogeneity character whose absolute
value at $a\in F^\times$ is $|a|^{\dim V/2}$.

There are finitely many rational nilpotent orbits.  On an orbit
through $e$, choose a rational normal triple and let $D(t)$
be its diagonal torus.  This torus is fixed by $\theta$ and
its algebraic image is connected, so $D(t)\in K_0$.
Inverse square scalars preserve each rational orbit by this
triple action.  For $K_0\times F^{\times2}$ the stabilizer of
$e$ contains $(D(t),t^2)$.  Its Lie algebra has a kernel
$\mathfrak k^e$ under projection to the scalar factor, and
the adjoint action on the scalar quotient is trivial.
Frobenius descent requires the
absolute homogeneity character on this subgroup to be its
stabilizer modulus.  The two sides are
\[
 |t|^{\dim V},\qquad
 |\det(\operatorname{Ad}D(t)\mid\mathfrak k^e)|
   =|t|^{\operatorname{tr}(\operatorname{ad}d\mid\mathfrak k^e)}.
\]
These characters differ by~\eqref{p:trace-neq}, so no orbit
admits a nonzero equivariant distribution with the required character.
Filtering the cone by these finitely many orbits proves $T=0$,
using the support exact sequence for locally constant test functions.
This establishes the Fourier-support condition for speciality;
\cite[Proposition~6.0.7]{AG} gives weak linear tameness.
\end{proof}

This is the connected-action form of
\cite[Proposition~7.3.7(ii)]{AG}. Over a nonarchimedean field,
the trace may lie on either side of $\dim V$. Over $\mathbb R$
or $\mathbb C$, the criterion in \cite[Proposition~7.3.7(i)]{AG}
requires $\operatorname{tr}(\operatorname{ad}d\mid\mathfrak k^e)<\dim V$.
Several of the EVII orbits below fail that inequality.
The complex EVII argument is given in \cite{GeComplex}.

To compute the trace, let $h_j$ and $p_j$ denote the
weight multiplicities of $d$ on the fixed and odd Lie spaces.
The raising map from fixed weight $j$ to odd weight $j+2$
is surjective for $j\ge0$ in each irreducible graded
$\mathfrak{sl}_2$ summand.  Its kernel consists of the fixed
highest vectors.  Consequently
\begin{equation}\label{p:trace-formula}
 \operatorname{tr}(\operatorname{ad}d\mid\mathfrak k^e)
     =\sum_{j\ge0}j(h_j-p_{j+2}).
\end{equation}

\subsection{The normal triples in EVII and the orthogonal descendants}

Table~\ref{p:evii-normal-table} lists the normal characteristics
of the complex EVII representation using Djokovi\'c's orbit
numbering \cite[Table~6]{Djokovic}. Completeness follows from
the Kostant--Sekiguchi correspondence and the classification of
nilpotent orbits in the real forms of $E_7$ \cite{DjokovicClass}.
See also \cite[\S1, Proposition~1, and Table~6]{Djokovic}.

Each normal characteristic is conjugate to a
$\mathfrak k$-dominant element in the Weyl orbit of a dominant
characteristic with labels in $\{0,1,2\}$. A finite root-system
calculation gives the $22$ listed elements. Jackson and No\"el's
EVII tables give the normal characteristics and the fixed and
odd graded dimensions \cite{JacksonNoel}.

The coordinates in our table are
$(\alpha_1(d),\ldots,\alpha_7(d))$ for the fixed Cartan and
root order used above.  We include the quadratic fixed-space
trace and the fixed zero-weight dimension to identify the
normal characteristics together with their linear traces.

\begin{center}\small
\begin{longtable}{@{}r c r r r@{}}
\caption{Normal characteristics and traces for the $22$ nonzero EVII orbits.}
\label{p:evii-normal-table}\\
\toprule
Orbit & Normal characteristic &
$\operatorname{tr}(d\mid\mathfrak k^e)$ &
$\operatorname{tr}(d^2\mid\mathfrak k)$ & $\dim\mathfrak k(0)$\\
\midrule\endfirsthead
\toprule
Orbit & Normal characteristic &
$\operatorname{tr}(d\mid\mathfrak k^e)$ &
$\operatorname{tr}(d^2\mid\mathfrak k)$ & $\dim\mathfrak k(0)$\\
\midrule\endhead
1 & $(1,0,0,0,0,0,0)$ & 16 & 32 & 47\\
2 & $(0,0,0,0,0,1,-2)$ & 16 & 32 & 47\\
3 & $(0,0,0,0,0,1,0)$ & 16 & 32 & 47\\
4 & $(1,0,0,0,0,0,-2)$ & 16 & 32 & 47\\
5 & $(1,0,0,0,0,1,-2)$ & 32 & 96 & 31\\
6 & $(0,0,0,0,0,0,2)$ & 0 & 0 & 79\\
7 & $(0,0,0,0,0,0,-2)$ & 0 & 0 & 79\\
8 & $(0,0,0,0,0,2,-2)$ & 32 & 128 & 47\\
9 & $(2,0,0,0,0,0,-2)$ & 32 & 128 & 47\\
10 & $(0,2,0,0,0,0,-2)$ & 44 & 192 & 37\\
11 & $(0,1,0,0,1,0,-2)$ & 48 & 224 & 21\\
12 & $(0,1,1,0,0,0,-3)$ & 48 & 224 & 21\\
13 & $(3,0,0,0,0,1,-2)$ & 52 & 416 & 31\\
14 & $(1,0,0,0,0,3,-6)$ & 52 & 416 & 31\\
15 & $(2,0,0,0,0,2,-4)$ & 60 & 384 & 31\\
16 & $(2,0,0,0,0,2,-2)$ & 44 & 384 & 31\\
17 & $(4,0,0,0,0,0,-2)$ & 60 & 512 & 47\\
18 & $(0,0,0,0,0,4,-6)$ & 60 & 512 & 47\\
19 & $(2,0,0,0,0,2,-6)$ & 44 & 384 & 31\\
20 & $(2,2,0,0,0,2,-6)$ & 84 & 960 & 19\\
21 & $(4,0,0,0,0,4,-6)$ & 84 & 1536 & 31\\
22 & $(4,0,0,0,0,4,-10)$ & 84 & 1536 & 31\\
\bottomrule
\end{longtable}
\end{center}

To compute these traces, take a normal characteristic $d=(d_1,\ldots,d_7)$.
A root
$\alpha=\sum n_i\alpha_i$ has weight $\sum n_i d_i$.
It belongs to the fixed Lie space when $n_7$ is even and
to the odd Lie space when $n_7$ is odd.
The seven-dimensional Cartan contributes to the fixed weight-zero
space. Applying~\eqref{p:trace-formula} gives the table. For example, orbit $20$
has positive fixed dimensions
\[
 h_2=14,\quad h_4=9,\quad h_6=6,\quad h_8=1
\]
and positive odd dimensions
\[
 p_2=10,\quad p_4=8,\quad p_6=2.
\]
Its trace is
$2(14-8)+4(9-2)+6\cdot6+8=84$.
The complete set, including the zero orbit, is
\begin{equation}\label{p:evii-traces}
 \{0,16,32,44,48,52,60,84\}.
\end{equation}
None of these values is $54$.
After extending scalars, every rational normal triple appears
in this list of geometric types. The trace inequality therefore
holds for every rational form, irrespective of how the geometric
orbits split over the base field.

For the orthogonal descendants, the trace can be read off from the
graded blocks of the defining representation.  Let $W=W_+\oplus W_-$
be the defining graded quadratic space.  Write $d_+$ or $d_-$
for an irreducible block of dimension $d$ whose highest
vector has the indicated parity.
Odd-dimensional blocks have symmetric multiplicity forms;
an even-dimensional block has an alternating multiplicity
form and occurs in pairs of opposite highest parity.
For $(\dim W_+,\dim W_-)=(9,1)$ or $(10,2)$, the possible
nontrivial blocks are precisely those in
Table~\ref{p:classical-blocks}.  The zero triple is included
as well.  The negative dimensions, one and two, account for the completeness
of the list: an odd block of dimension
$2s+1$ uses at least $s$ negative dimensions, and an even
pair of dimension $2s$ uses $2s$.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}c l r@{}}
\toprule
$(\dim W_+,\dim W_-)$ & Graded defining module & Trace\\
\midrule
$(9,1)$ & $1_+^{\oplus7}\oplus3_+$ & 14\\
$(9,1)$ & $1_+^{\oplus9}\oplus1_-$ & 0\\
$(10,2)$ & $1_+^{\oplus6}\oplus3_+^{\oplus2}$ & 28\\
$(10,2)$ & $1_+^{\oplus7}\oplus5_+$ & 28\\
$(10,2)$ & $1_+^{\oplus8}\oplus2_+\oplus2_-$ & 8\\
$(10,2)$ & $1_+^{\oplus8}\oplus1_-\oplus3_+$ & 16\\
$(10,2)$ & $1_+^{\oplus9}\oplus3_-$ & 0\\
$(10,2)$ & $1_+^{\oplus10}\oplus1_-^{\oplus2}$ & 0\\
\bottomrule
\end{tabular}
\caption{The orthogonal graded blocks and their fixed-centralizer traces.}
\label{p:classical-blocks}
\end{table}

To compute the entries, form $\Lambda^2W$ and use
\eqref{p:trace-formula}.  For the first nonzero row, the
block $3_+$ has weights $2,0,-2$ with parities $+,-,+$.
Its tensor product with the seven trivial even lines gives
seven fixed highest vectors of weight two. Its exterior
square has odd highest vector, so the trace is $14$.
The same exterior-square calculation gives
$28,28,8,16,0$ in the five nonzero-block rows for $(10,2)$.
The trace sets are consequently $\{0,14\}$ and
$\{0,8,16,28\}$, respectively.
An $A_1/T$ summand has trace zero, both for the zero
triple and for a nonzero normal triple.  Direct sums add
traces.  We obtain
\begin{equation}\label{p:all-trace-sets}
\begin{array}{c|r|l}
\text{derived symmetric type}&\dim V&
\operatorname{tr}(d\mid\mathfrak k^e)\\\hline
(D_4,D_4)+(A_1,T)&2&0\\
(D_4,D_4)+(A_1,T)^2&4&0\\
(D_5,B_4)&9&0,14\\
(D_5,B_4)+(A_1,T)&11&0,14\\
(D_6,D_5+T)&20&0,8,16,28\\
(D_6,D_5+T)+(A_1,T)&22&0,8,16,28\\
(E_7,E_6+T)&54&0,16,32,44,48,52,60,84.
\end{array}
\end{equation}
In each row the trace differs from the quotient dimension, so
Lemma~\ref{p:connected-trace} applies to all these connected descendant
actions.

\subsection{The \texorpdfstring{$E_6/F_4$}{E6/F4} normal symmetry}

The $D_4$ row is immediate because $V=0$. This leaves the row
$E_6/F_4$ in Table~\ref{p:descendant-table}. Rather than apply the trace
criterion here, we identify the normal symmetry in~\eqref{p:normal-eta}
with the action of a point of the fixed group.

\begin{lemma}\label{p:e6-normal-symmetry}
In the $E_6/F_4$ row, every $K_0$-invariant distribution
on $\mathfrak l^{-\theta}$ is fixed by $\eta$.
\end{lemma}

\begin{proof}
Let $\mathbf E=\mathbf L_{\rm der}$, a simply connected
group of type $E_6$.  The involution acts by inversion on
$Z(\mathbf E)=\mu_3$.  The natural map
\begin{equation}\label{p:e6-fixed-lift}
 \mathbf E^\theta\longrightarrow(\mathbf E_{\rm ad})^\theta
\end{equation}
is an isomorphism over $F$.  To prove this on geometric
points, lift a fixed adjoint point to $u\in\mathbf E$ and
write $\theta(u)=a u$ with $a\in\mu_3$.
There is a unique $b\in\mu_3$ with $b^2=a$.
Then $bu$ is fixed by $\theta$.  Uniqueness makes the
construction Galois equivariant; its kernel is trivial.
This also proves the algebraic assertion in
\eqref{p:e6-fixed-lift}.

The norm $m\theta(m)^{-1}=x$ is central in $\mathbf L$,
so the adjoint image of $m$ is fixed by $\theta$.
By~\eqref{p:e6-fixed-lift}, its action on
$[\mathfrak l,\mathfrak l]$ agrees with that of a rational
point of $\mathbf E^\theta(F)\subset K_0$.
Both actions fix the center of $\mathfrak l$ pointwise.
Thus $\eta=\operatorname{Ad}(m)$ has the same action on
the whole odd space as a point of $K_0$, proving the lemma.
\end{proof}

\subsection{The two product multiplicity bounds}

\begin{theorem}\label{gd:gp2}
Every bi-$H_0$-invariant distribution on $G$ is fixed by
$\tau$.  The same assertion holds for bi-$H$-invariant
distributions.  Consequently, for $J=H_0$ and for $J=H$,
\begin{equation}\label{p:gp2-ineq}
 \dim\operatorname{Hom}_{J}(\pi,\mathbf1)\,
 \dim\operatorname{Hom}_{J}(\pi^\vee,\mathbf1)\le1
\end{equation}
for every irreducible smooth admissible representation $\pi$
of $G$.
\end{theorem}

\begin{proof}
Let $\mathbf Y=\mathbf H_0\times\mathbf H_0$ and let
$\mathbf\Gamma=\mathbf Y\rtimes\langle\tau\rangle$
act on $\mathbf G$ by the two-sided action and the
anti-involution.  The action of $\tau$ on $\mathbf Y$
interchanges its factors.  Let $\epsilon$ be the character
trivial on $\mathbf Y$ and equal to $-1$ on $\tau$.
The desired distribution theorem is
\begin{equation}\label{p:sign-distributions}
 \mathcal D'(G)^{\Gamma,\epsilon}=0.
\end{equation}

We apply generalized Harish--Chandra descent
\cite[Corollary~3.2.2]{AG} to this reductive, possibly
disconnected algebraic group.  Proposition~\ref{p:connected-goodness}
shows that $\tau$ preserves every closed rational
$Y$-orbit.  It is therefore admissible in
\cite[Definition~6.0.1]{AG}.  Proposition~6.0.2 of that
paper passes admissibility to the normal symmetry.
At a closed orbit, choose the representative $m$ and use the graph
stabilizer described in Lemma~\ref{p:normal-action}.
The quotient normal space is $V$ in
\eqref{p:normal-quotient}, and adjoining the reversing
symmetry changes neither its fixed central complement nor
its nullcone. In the comparison of secondary normal spaces the
invariant summand is the central odd space
in~\eqref{p:normal-quotient}, fixed pointwise by
Lemma~\ref{p:normal-action}.

Suppose that the sign-equivariant distribution space on
$R(V)$ is zero.  Since $\eta^2$ is a graph-group action,
it acts as the identity on $K_0$-invariant distributions.
The two projectors $(1\pm\eta)/2$ show that the assumed
vanishing is equivalent to $\eta$-invariance of all
$K_0$-invariant distributions on $R(V)$.
For the rows of~\eqref{p:all-trace-sets}, weak linear
tameness now implies the same invariance on $Q(V)=V$.
For the identity row the assertion is immediate because the quotient
is zero, while for the $E_6/F_4$ row it follows from
Lemma~\ref{p:e6-normal-symmetry}.
Thus, for each closed orbit, vanishing of the sign-equivariant
distributions on the regular part of the normal space implies
their vanishing on the quotient normal space. Applying the descent
corollary now yields~\eqref{p:sign-distributions}.

The statement for $H$ follows because bi-$H$-invariance
implies bi-$H_0$-invariance. The map $\tau$ preserves each
subgroup, and the Gelfand--Kazhdan criterion
\cite[Theorem~8.1.5]{AG} gives~\eqref{p:gp2-ineq}
separately for $H_0$ and $H$.
\end{proof}

\section{Rational incidence in type \texorpdfstring{$E_6$}{E6}}
\label{geo:section}

The vanishing problem for the node-seven Levi leads to two loci
in its Lie algebra: one defined by a rank condition in a $D_5$ Levi,
and the other by the local closure of the EIII moment image.
Our aim is to show that neither contains an $F$-distinguished nilpotent.

The boundary of $\mathcal O_{A_4}$ illustrates why a dimension
estimate alone is insufficient. A rational element of type $D_4(a_1)$
has geometric orbit dimension $58$, below the bound $60$ for the first
incidence, yet its two-dimensional triple centralizer torus may
be anisotropic. In that case Galois permutes the three geometric
connected components of the partial Springer fiber transitively,
whereas a rational flag would determine a fixed component. For the first incidence we construct
such a flag over $F$. For the EIII closure it suffices to construct
one over a fixed extension of $2$-power degree, since the obstruction
persists over every extension of degree prime to three.

Throughout this section, nilpotent elements have zero central coordinate.

\subsection{A closed incidence over the flag variety}

Let $\mathbf M$ be the $E_6$ Levi of split adjoint $E_7$, and let
$\mathbf Q=\mathbf L\mathbf V\subset\mathbf M$ be the parabolic associated
with the middle orbit $(1,1,1)$ of Section~\ref{pf:section}. Its derived Levi has type $D_5$, and
$\dim\mathbf V=16$. Let $\mathbf L_0$ be the connected reductive subgroup
of $\mathbf L$ occurring in that orbit, and put
$\mathbf S=\mathbf L_0\mathbf V$. In the ten-dimensional orthogonal
module $W$ for $\mathfrak l^{\mathrm{der}}$, the derived algebra of
$\mathbf L_0$ is the standard $\mathfrak{so}_8$. Thus
\[
 W=W_8\perp W_2,\qquad
 \mathfrak l^{\mathrm{der}}=\mathfrak{so}(W),\qquad
 \mathfrak l_0^{\mathrm{der}}=\mathfrak{so}(W_8).
\]
We impose the rank condition at the Lie algebra level, where the
identifications are independent of the finite central cover.

Choose an invariant nondegenerate symmetric form on $\mathfrak m$ whose
restriction to the center is nondegenerate. For the resulting orthogonal
complement one has
\begin{equation}
 \mathfrak s^\perp=
  (\mathfrak l_0^\perp\cap\mathfrak l)\oplus\mathfrak v
  \subset\mathfrak q.
 \label{geo:annihilator}
\end{equation}
Indeed $\mathfrak v^\perp=\mathfrak q$, the Levi algebra is orthogonal to
$\mathfrak v$, and $\mathfrak v$ pairs nondegenerately with the opposite
nilradical. Moreover the $\mathfrak{so}(W)$ projection of an element of
$\mathfrak l_0^\perp\cap\mathfrak l$ has the form
\[
 \begin{pmatrix}0&A\\-A^*&B\end{pmatrix}.
\]
Its image lies in $\operatorname{im}(A)\oplus W_2$ and has dimension at
most four. The conditions involving the center of $\mathbf L_0$ give further
restrictions on this locus.

Let $E_4\subset\mathfrak q$ be the locus on which the
$\mathfrak{so}(W)$ projection to the Levi quotient has rank at most four.
Let $C_4\subset\mathfrak{so}(W)$ be the nilpotent part of this rank locus,
and let $C_{28}$ be the union of nilpotent orbits of dimension at most
$28$. Consider the adjoint incidence maps
\[
 \begin{split}
 \mu_4:\mathbf M\times^{\mathbf Q}E_4&\longrightarrow\mathfrak m,\\
 \mu_4^{\mathrm{nil}}:
 \mathbf M\times^{\mathbf Q}(C_4+\mathfrak v)&\longrightarrow\mathfrak m,\\
 \mu_{28}:X_{28}:=
 \mathbf M\times^{\mathbf Q}(C_{28}+\mathfrak v)&\longrightarrow\mathfrak m.
 \end{split}
\]

\begin{proposition}\label{geo:proper-incidence}
The three maps are proper, and their images on $F$-points are closed
for the local topology. Furthermore
\begin{equation}
 \overline{\operatorname{Ad}(\mathbf M(F))\mathfrak s^\perp(F)}^{\,F}
   \cap\mathcal N_{\mathfrak m}(F)
 \subset
 \mu_4^{\mathrm{nil}}
 \bigl((\mathbf M\times^{\mathbf Q}(C_4+\mathfrak v))(F)\bigr)
 \subset\mu_{28}(X_{28}(F)).
 \label{geo:rational-incidence-inclusion}
\end{equation}
Every geometric nilpotent orbit in the last image has dimension at
most $60$.
\end{proposition}

\begin{proof}
The Levi quotient map is $\mathbf Q$-equivariant and $\mathbf V$
acts trivially on the target. The rank locus and $C_4$ are closed
and conjugation invariant. The same holds for $C_{28}$ by lower
semicontinuity of orbit dimension. Each incidence is thus closed in
$(\mathbf M/\mathbf Q)\times\mathfrak m$. Projectivity of the flag
variety gives properness.

For closedness of the image on $F$-points in the local topology,
consider a convergent sequence of points in the image. By compactness
of $(\mathbf M/\mathbf Q)(F)$, the corresponding flags have a convergent subsequence. The limiting
pair still satisfies the incidence conditions.

The split Bruhat cells have rational representatives and are
products of split root groups. Thus
$\mathbf M(F)\longrightarrow(\mathbf M/\mathbf Q)(F)$ is surjective,
and each rational incidence point for $\mu_4$ can be represented
by $[g,Y]$ with $g\in\mathbf M(F)$ and $Y\in E_4(F)$.

By \eqref{geo:annihilator} and the rank calculation,
$\operatorname{Ad}(\mathbf M(F))\mathfrak s^\perp(F)$ lies in the rational
image of $\mu_4$. The image is closed and therefore contains the local closure. If the
image of $[g,Y]$ is nilpotent, then so is $Y$. A cocharacter defining
$\mathbf Q$ contracts $Y$ to its Levi projection. Since the nilpotent
cone is closed, that projection is nilpotent and has zero central
coordinate. It belongs to $C_4(F)$.

For a nilpotent skew-adjoint operator with partition $\lambda$ of ten,
every even part has even multiplicity, and
\begin{equation}
 \operatorname{rank}x=10-\ell(\lambda),\qquad
 \dim\mathcal O_\lambda
 =45-\frac12\left(\sum_j(\lambda'_j)^2-
                       \#\{i:\lambda_i\text{ is odd}\}\right).
 \label{geo:orthogonal-dimension}
\end{equation}
Decompose $\mathfrak{so}(W)=\Lambda^2W$ under a triple for $x$.
Each irreducible summand contributes one vector to the kernel of
$\operatorname{ad}x$. To count these summands, use Clebsch--Gordan
and $\Lambda^2V_d=V_{2d-3}\oplus V_{2d-7}\oplus\cdots$, where
$V_d$ has dimension $d$. This gives the centralizer dimension
in~\eqref{geo:orthogonal-dimension}. The parity condition and $\ell(\lambda)\ge6$ give precisely
\[
\begin{array}{c|rrrrrrr}
\lambda&1^{10}&2^21^6&31^7&2^41^2&32^21^3&3^21^4&51^5\\\hline
\dim\mathcal O_\lambda&0&14&16&20&24&26&28.
\end{array}
\]
The only further partition with orbit dimension at most $28$ is
$(3^2,2^2)$, of rank six. Hence $C_4\subset C_{28}$. Finally
\[
 \dim X_{28}=16+28+16=60.
\]
The geometric image is $\mathbf M$-stable; every orbit it contains has
dimension at most $60$. This proves the proposition.
\end{proof}

\subsection{Rational forms of the small orbits}

We next determine which rational nilpotents can be distinguished in the
range of Proposition~\ref{geo:proper-incidence}.

\begin{lemma}\label{geo:small-centralizers}
Let $\mathbf E$ be a split semisimple group of type $E_6$ over $F$.
Every rational nilpotent of geometric orbit dimension at most $56$, and
every rational nilpotent of type $A_4$, has a nontrivial $F$-split torus
in its triple centralizer. The assertion is unchanged by a central
isogeny of $\mathbf E$. If a split central torus is adjoined, the
resulting torus can be chosen noncentral in the ambient group.
\end{lemma}

\begin{proof}
We work first in the simply connected group. The last two columns
describe the identity component and the component group of the
geometric triple centralizer in that group.
\[
\begin{array}{c|r|c|c}
\text{orbit}&\text{dimension}&\text{connected reductive type}
                                  &\text{component group}\\\hline
0&0&E_6&1\\
A_1&22&A_5&1\\
2A_1&32&B_3+T_1&1\\
3A_1&40&A_2+A_1&1\\
A_2&42&A_2+A_2&C_2\\
A_2+A_1&46&A_2+T_1&1\\
2A_2&48&G_2&C_3\\
A_2+2A_1&50&A_1+T_1&1\\
A_3&52&B_2+T_1&1\\
2A_2+A_1&54&A_1&C_3\\
A_3+A_1&56&A_1+T_1&1\\
A_4&60&A_1+T_1&1.
\end{array}
\]
These types and dimensions are recorded in the $E_6$ tables of
\cite{Atlas,AH,FJLS}. Determining isotropy over the base field requires more than these
geometric types: we must also determine the group forms and component
actions.

We first treat the six rows with a $T_1$ factor and trivial
component group, namely $2A_1$, $A_2+A_1$, $A_2+2A_1$, $A_3$,
$A_3+A_1$, and $A_4$. For each orbit choose a principal triple
$\gamma_0$ over $F$ in a split Bala--Carter Levi $\mathbf L$, and put
$\mathbf C=C_{\mathbf E^{\mathrm{sc}}}(\gamma_0)$ and
$\mathbf S=Z(\mathbf L)^\circ$. One has
$C_{\mathbf E^{\mathrm{sc}}}(\mathbf S)=\mathbf L$ and
$C_{\mathbf L}(\gamma_0)^\circ=\mathbf S$. Thus
$C_{\mathbf C}(\mathbf S)^\circ=\mathbf S$, so $\mathbf S$ is a
split maximal torus of $\mathbf C$. In particular
$Z(\mathbf C)^\circ$ is a split one-dimensional torus.

In these six cases the full centralizer $\mathbf C$ is connected.
Composing any element of the normalizer of $\mathbf L$ with a suitable
element of $\mathbf L$ gives an element centralizing $\gamma_0$, and
$C_{\mathbf L}(\gamma_0)=Z(\mathbf L)$, so
$N_{\mathbf C}(\mathbf S)/Z(\mathbf L)\simeq N_W(W_L)/W_L$. In each of
the six cases $Z(\mathbf L)$ is connected, because the roots of
$\mathbf L$ span a saturated sublattice of the weight lattice, and
$N_W(W_L)/W_L$ has the order of the Weyl group of $\mathbf C^\circ$
(namely $48,6,2,8,2,2$). Hence
$N_{\mathbf C}(\mathbf S)=N_{\mathbf C^\circ}(\mathbf S)$ and
$\mathbf C=\mathbf C^\circ$.

A geometrically conjugate rational triple is $g\gamma_0g^{-1}$,
with $g^{-1}\tau(g)\in\mathbf C(\overline F)$ for all
$\tau\in\operatorname{Gal}(\overline F/F)$. Because $\mathbf C$
is connected, these elements fix $Z(\mathbf C)^\circ$ pointwise
under conjugation. Thus the central torus remains split in each
rational form.

For the remaining rows, use the split subsystem groups
\begin{equation}
 (\operatorname{SL}_6\times\operatorname{SL}_2)/\mu_2^{\mathrm{diag}},
 \qquad
 (\operatorname{SL}_3^3)/\mu_3^{\mathrm{diag}}
 \subset\mathbf E^{\mathrm{sc}}.
 \label{geo:binary-ternary-groups}
\end{equation}
Their Lie algebra decompositions are
\begin{align}
 \mathfrak e_6&=\mathfrak{sl}_6\oplus\mathfrak{sl}_2
                   \oplus(\Lambda^3F^6\otimes F^2),\label{geo:binary}\\
 \mathfrak e_6&=\mathfrak{sl}(A)\oplus\mathfrak{sl}(B)
       \oplus\mathfrak{sl}(C)\oplus(A\otimes B\otimes C)
       \oplus(A^*\otimes B^*\otimes C^*).
 \label{geo:ternary}
\end{align}
The roots with even $\alpha_2$-coefficient form a system of type
$A_5+A_1$. Those with $\alpha_4$-coefficient divisible by three
form a system of type $3A_2$. The corresponding models and their
$27$-dimensional modules are described in \cite[\S\S2--3]{Manivel}.

These faithful modules give the kernels in
\eqref{geo:binary-ternary-groups}. In the binary model the module is
$(F^6\otimes F^2)\oplus\Lambda^4F^6$. A central pair $(a,b)$ acts
trivially exactly when $ab=a^4=1$, $a^6=b^2=1$, giving the diagonal
$\mu_2$. In the ternary model the module is
$(A^*\otimes B)\oplus(B^*\otimes C)\oplus(C^*\otimes A)$. Its
kernel consists of triples of equal cube roots of unity.

Write $V_d=\operatorname{Sym}^{d-1}F^2$. For $A_1$, take the external
factor in~\eqref{geo:binary}. Its triple centralizer is the injected
$\operatorname{SL}_6$. For $3A_1$, take $F^6=V_2\otimes F^3$, with
trivial triple in the external factor. The centralizer in
$\operatorname{SL}_6$ has determinant condition $\det(B)^2=1$ and is
$\operatorname{SL}_3\times\mu_2$. Its nonidentity component contains
$-I_6$, which is identified with $-I_2$ by the binary kernel. The full
triple centralizer is therefore
$\operatorname{SL}_3\times\operatorname{SL}_2$. There are no invariant
vectors in the cross term, since
\[
 \Lambda^3(V_2\otimes F^3)
   =(V_4\otimes\Lambda^3F^3)
        \oplus(V_2\otimes\mathbb S_{(2,1)}F^3).
\]
Hilbert 90 gives $H^1(F,\operatorname{SL}_6)=1$ and
$H^1(F,\operatorname{SL}_3\times\operatorname{SL}_2)=1$.
The centralizer cocycle of any rational triple in either orbit is
therefore trivial, so its centralizer remains split.

For $A_2$, take $A=V_3$ and trivial triples on $B,C$ in
\eqref{geo:ternary}. The connected centralizer is
$(\mu_3\times\operatorname{SL}_3^2)/\mu_3^{\mathrm{diag}}
\simeq\operatorname{SL}_3^2$.

For $2A_2+A_1$, take $A=B=V_3$ and $C=V_2\oplus V_1$. The connected
torus is $c\mapsto\operatorname{diag}(c,c,c^{-2})$ in the third factor.
The two invariant lines have weights $c^2,c^{-2}$. Thus its root is
$2$ and its primitive coroot is $1$; the connected centralizer is
$\operatorname{SL}_2$. Its component group has order three.

For $A_2$, the component cocycle becomes trivial over an extension
$E/F$ of degree at most two. Over $E$, the remaining $\operatorname{SL}_3^2$ cocycle is
trivial. If Galois interchanges the two factors, their descent is a
restriction of scalars of split $\operatorname{SL}_3$ and has positive
split rank. Otherwise each factor is an $F$-form of $\operatorname{SL}_3$
split by $E$. An inner form cannot be a degree-three division algebra,
since its index divides $[E:F]$. An outer form is the special unitary
group of a three-dimensional hermitian space over a quadratic
extension. Its associated six-dimensional $F$-quadratic form is
isotropic because $u(F)=4$. Hence the hermitian space is isotropic.

For $2A_2+A_1$, the component torsor acquires a point over an
odd-degree extension. The remaining $\operatorname{SL}_2$ cocycle is trivial
there. Since the index of a quaternion division algebra is two, an
nonsplit inner $A_1$ form stays nonsplit over any odd-degree
extension. Thus the derived centralizer in this case is split over $F$.

For $2A_2$, every rational $G_2$ form is an octonion automorphism
group. Its eight-dimensional norm is isotropic, so the octonion
algebra and its automorphism group are split. The zero orbit has
the split ambient group as centralizer.

The equality $u(F)=4$ includes dyadic local fields; see
\cite[Proposition~9.2]{CasselmanQuadratic}. We have obtained a
noncentral split torus in each case. Central isogenies preserve split
rank, and the finite central kernels do not kill a nonconstant
cocharacter. These tori give the required split tori for all central forms,
as well as after adjoining a split central torus.
\end{proof}

\subsection{The three branches at \texorpdfstring{$D_4(a_1)$}{D4(a1)}}

\begin{lemma}\label{geo:three-branches}
For a split $D_4(a_1)$ triple in $E_6^{\mathrm{sc}}$, the connected
centralizer is a split two-dimensional torus $T$, and the component
group is the constant group $S_3$. Its action on
$X^*(T)\otimes\mathbb Q$ is the standard representation. A rational
form of the triple has anisotropic connected centralizer exactly when
its component cocycle $\alpha:\Gamma_F\to S_3$ has image containing a
three-cycle.

Suppose an $F$-defined space attached equivariantly to this triple has
three geometric connected components, with the transitive $S_3$
action. At an anisotropic rational form it has no point over any
finite extension $E/F$ of degree prime to three.
\end{lemma}

\begin{proof}
Choose the triple in a standard $D_4$ Levi, whose central torus is
$T$. In the split Albert model, the $27$-dimensional module has three
one-dimensional summands and three triality summands of dimension
eight. On a finite cover of $T$ their weights are
\[
 a^2,b^2,c^2\quad\text{and}\quad bc,ca,ab,\qquad abc=1.
\]
Permuting the three diagonal entries gives the standard $S_3$ action
on the rational character space of $T$. The $D_4(a_1)$ triple has
vector partition $(5,3)$; its weighted diagram has value two on the
three outer vertices and zero on the central vertex. It is invariant
under triality. Each such normalizer permutation can therefore be composed with
an inner element of $\operatorname{Spin}_8$ to centralize the triple.
The correcting element acts trivially on the Levi center, leaving
the standard faithful component action on $T$.
The geometric component group is $S_3$. Since $T$ is split, Galois
acts trivially on its character lattice, and faithfulness forces the
component group scheme to be constant.

The connected part of a centralizer cocycle acts trivially on $T$.
For a rational twist, the Galois action on its rational character space
is consequently the standard representation twisted by $\alpha$.
The dimensions of the invariant spaces for $1,C_2,C_3,S_3$ are
$2,1,0,0$, respectively. This proves the anisotropy assertion.

The base Galois action on the three components commutes with the
constant $S_3$ action. Its centralizer in the symmetric group on three
letters is trivial, so the base action fixes all three components.
At the rational twist the component action is $\alpha$. If its image
contains a three-cycle, it fixes no letter. On restriction to
$\Gamma_E$, the index of its image divides $[E:F]$. Over an extension of
degree prime to three the image order is still divisible by three,
and hence its action still has no fixed letter. A rational point would determine a
Galois-fixed component, which is impossible.
\end{proof}

The orbit induced from zero in an $A_3$ Levi is $A_4$, with birational induction
\cite[Table~8]{Westaway}. The degeneration $(A_4,D_4(a_1))$ has
singularity $3C_2$, with $S_3$ acting transitively on its three
branches \cite[\S6.2.4, \S8.2, Table~5]{FJLS}. These statements
apply over $\overline F$ by characteristic-zero base change of
the split Chevalley incidence varieties.

\begin{lemma}\label{geo:springer-fibers}
Let $\mathbf E=E_6^{\mathrm{ad}}$, and let $\mathbf P$ be a split
parabolic whose Levi has derived type $A_3$. The partial Springer map
\[
 \mathbf E\times^{\mathbf P}\mathfrak n_P
       \longrightarrow\overline{\mathcal O_{A_4}}
\]
has precisely three connected geometric components over a
$D_4(a_1)$ element, permuted naturally by $S_3$. At a rational
form with anisotropic connected centralizer this fiber has no point
over an extension of degree prime to three.
\end{lemma}

\begin{proof}
There is one Weyl-conjugacy class of $A_3$ Levi subgroups in $E_6$.
In our numbering the three-vertex chains are
$134,234,345,456,245$. Longest elements in the $A_4$ chains
$1342,1345,3456,2456$ join these five possibilities. Birational
induction is independent of the parabolic with a fixed Levi, so the
$A_3$ induction statement applies to each such $\mathbf P$.

The source is smooth, and its proper birational map factors
through the normalization of $\overline{\mathcal O_{A_4}}$. The
resulting proper birational map to a normal variety has connected
fibers by Stein factorization. The normalization fiber over
$D_4(a_1)$ consists of the three branches in $3C_2$. The partial Springer fiber is therefore the disjoint union of
the connected inverse images of these three points. Its three components carry the natural $S_3$ action.

Lemma~\ref{geo:three-branches} gives the assertion over finite
extensions of degree prime to three.
\end{proof}

\begin{theorem}\label{geo:small-image}
The rational image $\mu_{28}(X_{28}(F))$ contains no
$F$-distinguished nilpotent. The assertion holds for the node-seven Levi
$\mathbf M$, and for the corresponding incidence in every split
semisimple central form of type $E_6$.
\end{theorem}

\begin{proof}
Formula~\eqref{geo:orthogonal-dimension} gives the eight partitions
\[
 1^{10},\quad2^21^6,\quad31^7,\quad2^41^2,\quad32^21^3,
 \quad3^21^4,\quad51^5,\quad3^22^2
\]
in $C_{28}$, with orbit dimensions
$0,14,16,20,24,26,28,28$. For a stratum of dimension at most $24$,
the incidence image has dimension at most $56$, and
Lemma~\ref{geo:small-centralizers} excludes distinguished elements there.

For the remaining three partitions, we construct rational flags
whose stabilizers have Levi derived type $A_3$. If
$\lambda=(3^2,1^4)$, let $W_2=\operatorname{im}x^2$ and choose
any rational line $W_1\subset W_2$. The plane $W_2$ is isotropic,
$W_2^\perp=\ker x^2$, and the partition gives
$xW_2=0$ and $xW_2^\perp\subset W_2$. Skew-adjointness shows
that $x$ strictly lowers the self-dual flag
\[
 0\subset W_1\subset W_2\subset W_2^\perp
      \subset W_1^\perp\subset W.
\]
Its stabilizer has Levi, up to central isogeny,
$\operatorname{GL}_1^2\times\operatorname{SO}_6$, of derived
type $A_3$.

For $\lambda=(5,1^5)$, put
$W_1=\operatorname{im}x^4$ and $W_2=\operatorname{im}x^3$.
They have dimensions one and two, and $x$ strictly lowers the
same self-dual flag. This follows from
$\operatorname{im}(x^j)^\perp=\ker(x^j)$ on the single block
of length five; the remaining blocks are annihilated by $x$.
Thus this flag again gives a Levi of derived type $A_3$.

If $\lambda=(3^2,2^2)$, put $W_4=\ker x$. It has dimension four
and lies in $\operatorname{im}x$, because every block has length at
least two. Thus $W_4$ is isotropic, since
$(\operatorname{im}x)^\perp=\ker x$. Moreover
$x\operatorname{im}x=\operatorname{im}x^2\subset\ker x$.
The operator lies in the nilradical of the stabilizer of $W_4$,
whose Levi is $\operatorname{GL}_4\times\operatorname{SO}_2$ up to
central isogeny, again of derived type $A_3$.

Each flag in the preceding constructions is rational. We refine
$\mathbf Q$ using the corresponding Levi flag to obtain a rational
$E_6$ parabolic $\mathbf P$ of Levi type $A_3$. For every $Y=x+v$ in the original incidence, $Y$ belongs to
$\mathfrak n_P$. Its rational incidence point therefore gives a
rational point in the partial Springer fiber over its image. The
geometric image is contained in $\overline{\mathcal O_{A_4}}$.

The $A_4$ stratum has a split centralizer torus by
Lemma~\ref{geo:small-centralizers}; the anisotropic rational forms
in the $D_4(a_1)$ stratum have no partial Springer point by
Lemma~\ref{geo:springer-fibers}. All other orbits in this closure
have dimension at most $56$. The other $60$-dimensional orbit,
$D_4$, cannot occur in the boundary of the $A_4$ orbit. These are all the possibilities for the image.

Central isogenies induce isomorphisms of the flag varieties and
Lie algebra incidences, so the argument applies to all central forms. Adjoining the split center of $\mathbf M$ adds only a
zero coordinate at nilpotent points, and each split torus in the
derived centralizer remains noncentral in $\mathbf M$.
\end{proof}

\subsection{The EIII moment image}

Let $\mathbf E=E_6^{\mathrm{ad}}$ and let $\mathbf R\subset\mathbf E$
be the split Levi of type $D_5+T_1$. Write
$\mathfrak p_{\mathrm{III}}=\mathfrak r^\perp$ for its symmetric
complement. This is the negative space of the split EIII involution.
A nilpotent point in the local closure need not be a limit of
conjugates of nilpotent vectors; semisimple vectors must be accounted
for as well. We handle them by placing a dense open subset of the
symmetric complement in a proper incidence over a fixed finite extension,
and then pass to the limit.

\begin{theorem}\label{geo:eiii-closure}
Set
\[
 \mathcal M_{\mathrm{III},F}
 =\overline{\operatorname{Ad}(\mathbf E(F))
                    \mathfrak p_{\mathrm{III}}(F)}^{\,F}.
\]
Then
\[
 \mathcal M_{\mathrm{III},F}\cap\mathcal N(F)
     \subset\overline{\mathcal O_{A_4}}(F),
\]
and this intersection contains no $F$-distinguished nilpotent.
\end{theorem}

\begin{proof}
We construct a split toral section in the binary model
\eqref{geo:binary}. Over $F(i)$, with $i^2=-1$, put
\[
 t=\left[
  \operatorname{diag}(-i,i,i,i,i,i),
  \operatorname{diag}(i,-i)\right].
\]
Both representatives have determinant one. Their squares form the
binary diagonal $\mu_2$ kernel, and changing $i$ to $-i$ multiplies
by that kernel. Thus $t$ is an $F$-rational involution in the split
quotient torus. Its fixed dimensions on
$\mathfrak{sl}_6,\mathfrak{sl}_2$, and the cross term are
$25,1,20$. The fixed cross terms are
$\Lambda^2F^5$ and its dual. Along with
$\mathfrak{gl}_5$ and the remaining toral direction, they give the
split fixed algebra $\mathfrak{so}_{10}+\mathfrak t_1$.

Take the internal root $\operatorname{SL}_2$ on the first two
coordinates of $F^6$, and the external $\operatorname{SL}_2$.
They commute, and $t$ negates both pairs of root vectors. Write
$x_j=e_j+f_j$, and put $\mathfrak a=Fx_1+Fx_2$. Each $x_j$ is
split semisimple: the determinant-one matrix
$\left(\begin{smallmatrix}1&-1/2\\1&1/2\end{smallmatrix}\right)$
conjugates the diagonal Cartan generator to $e+f$. Thus
$\mathfrak a\subset\mathfrak p_{\mathrm{III}}$ is a split toral
section.

Under these two commuting factors,
\begin{equation}
 \mathfrak e_6=(V_3,1)\oplus(1,V_3)\oplus16(1,1)
       \oplus8(V_2,1)\oplus8(1,V_2)\oplus6(V_2,V_2).
 \label{geo:eiii-branching}
\end{equation}
To see this directly, restrict
$F^6=V_2\oplus F^4$. Its traceless endomorphisms give
$(V_3,1)\oplus16(1,1)\oplus8(V_2,1)$, and
$\Lambda^3(V_2\oplus F^4)=8V_1\oplus6V_2$ supplies the last
two cross terms. The external traceless endomorphisms supply
$(1,V_3)$.

For generic $y=ax_1+bx_2$, the adjoint eigenvalues are zero with
multiplicity $18$, $\pm2a,\pm2b$ with multiplicity one,
$\pm a,\pm b$ with multiplicity eight, and $\pm a\pm b$ with
multiplicity six. Its centralizer is the split Levi $\mathbf L$
of type $A_3+T_3$. The derived subgroup is the injected
$\operatorname{SL}_4$: the ambient central kernel $\mu_3$ meets
its center $\mu_4$ trivially. The quotient is a split torus, so
\begin{equation}
 H^1(K,\mathbf L)=1
 \quad\text{for every field extension }K/F.
 \label{geo:eiii-h1}
\end{equation}
In the zero-weight algebra, $t$ negates $\mathfrak a$ and
fixes the other sixteen directions in~\eqref{geo:eiii-branching}.
Hence the differential
of $\mathbf R\times\mathfrak a\to\mathfrak p_{\mathrm{III}}$
is surjective at a generic point. Its geometric image contains a
nonempty $F$-defined Zariski open subset $U$ on which the
eigenvalues remain distinct with the indicated multiplicities.

For $x\in U(F)$, the four eigenvalues of multiplicity eight are
roots of
\[
 (T^2-a^2)(T^2-b^2)\in F[T].
\]
The splitting field is contained in a tower of at most three
quadratic extensions: first split the quadratic with roots
$a^2,b^2$, and then extract both square roots.

Since we will use closedness of the rational incidence image, the
field of definition must be chosen uniformly for all $x$. To obtain a single finite
Galois $2$-extension $E/F$ containing all these splitting fields, take the compositum of all quadratic extensions
starting from $F$ and repeat the operation at the next two stages.
Each compositum is finite because local fields have finite square-class
group. Each stage is stable under the preceding Galois action.

Every $x\in U(F)$ is geometrically conjugate to a point
$y=ax_1+bx_2\in\mathfrak a(E)$. The conjugacy torsor has
stabilizer $\mathbf L$; equation~\eqref{geo:eiii-h1} shows that
$x$ and $y$ are conjugate by $\mathbf E(E)$.
Choose a split parabolic $\mathbf P$ with Levi $\mathbf L$ and
consider the proper incidence map
\[
 \mathbf E\times^{\mathbf P}
   (\mathfrak z(\mathfrak l)+\mathfrak n_P)
           \longrightarrow\mathfrak e_6.
\]
Its image on $E$-points is closed, as in
Proposition~\ref{geo:proper-incidence}. It contains
$\operatorname{Ad}(\mathbf E(F))U(F)$, since
$\mathfrak a\subset\mathfrak z(\mathfrak l)$.
A nonempty Zariski open subset of an affine space over $F$ is
dense in its local topology. The closed $E$-point image therefore
contains $\mathcal M_{\mathrm{III},F}$.

At a nilpotent point, contraction to the Levi forces the central
coordinate to vanish, so the lift is a point in the partial
Springer variety for $\mathbf P$. The geometric image is
$\overline{\mathcal O_{A_4}}$, proving the first inclusion.
If its type is $D_4(a_1)$ with anisotropic connected centralizer,
Lemma~\ref{geo:springer-fibers} forbids such an $E$-point because
$[E:F]$ is prime to three. The remaining forms of $D_4(a_1)$ have a nontrivial
split torus by Lemma~\ref{geo:three-branches}. For $A_4$ and the
orbits of dimension at most $56$, the same conclusion follows
from Lemma~\ref{geo:small-centralizers}. This proves the theorem.
\end{proof}

\section{Moment support and tempered periods}
\label{mv:section}

Three kinds of periods remain after the orbit calculation in
Section~\ref{pf:section}. In the middle case, a functional on a
Jacquet module can be viewed as a period of the inducing representation.
This puts the middle period, the open $F_4$-period, and the two EIII
periods in a form to which the moment-support theorem of Gourevitch
and Sayag applies. It confines the Whittaker orbits to local moment-image
closures. By Section~\ref{geo:section}, these closures contain none of the
distinguished orbits required by Theorem~\ref{wt:distinguished} for a
tempered representation.

\subsection{The boundary character}

We retain the notation $\mathbf Q=\mathbf L\mathbf V$ and
$\mathbf S=\mathbf L_0\mathbf V$ of Section~\ref{geo:section}. Recall the roots
$\beta_i$ of~\eqref{p:strong-roots} and the inducing character
$f=\beta_1+\beta_2+\beta_3=(2,3,4,6,5,4,3)$.
The maximal torus of
$\mathbf L_0$ is $\mathbf T_0=\ker\beta_2$. Put
\[
 D_Q(q)=\det(\operatorname{Ad}(q)|_{\mathfrak v}),\qquad
 \delta_Q=|D_Q|_F,\qquad
 \kappa_u=|f|_F^{3/2-u}|_{\mathbf L_0(F)}.
\]

\begin{lemma}\label{mv:middle-character}
On the full rational group $\mathbf L_0(F)$ one has
\[
 D_Q=f^4,\qquad \delta_Q^{1/2}=|f|_F^2.
\]
For every smooth representation $\sigma$ of $\mathbf M(F)$ and every
real $u$, ordinary Jacquet projection gives an isomorphism
\begin{equation}
 \operatorname{Hom}_{\mathbf L_0(F)}(r_Q\sigma,\kappa_u)
 \simeq
 \operatorname{Hom}_{\mathbf S(F)}
       (\sigma,|f|_F^{7/2-u}).
 \label{mv:jacquet-period}
\end{equation}
\end{lemma}

\begin{proof}
The sum of the sixteen radical roots is
\[
 d_V=(8,0,4,0,-4,-8,0)=4f-12\beta_2.
\]
This is an equality in the character lattice of the adjoint $E_7$
torus. Restriction to $\mathbf T_0$ therefore gives
$D_Q=f^4$. The group $\mathbf L_0$ is connected, and restriction of its
algebraic characters to a maximal torus is injective. It follows that the equality holds for algebraic characters, and hence
at all rational points, whether or not they lift to a chosen central
cover. Taking absolute values proves the modulus identity.

Let $p:\sigma\to\sigma_V$ be the ordinary Jacquet quotient. The
normalized Levi action is
\[
 r_Q\sigma(l)[v]=\delta_Q(l)^{-1/2}[\sigma(l)v].
\]
For $\ell$ in the left-hand space of~\eqref{mv:jacquet-period},
$\Lambda=\ell\circ p$ satisfies
\[
 \Lambda(\sigma(lv)w)
 =\kappa_u(l)\delta_Q(l)^{1/2}\Lambda(w)
 =|f(l)|_F^{7/2-u}\Lambda(w).
\]
Conversely a functional with this transformation law annihilates
$\sigma(v)w-w$ for every $v\in\mathbf V(F)$, and factors uniquely
through $p$. With the normalized action, the resulting character is
$\kappa_u$, as required.
\end{proof}

In the two central directions $c=\beta_1^\vee+\beta_3^\vee$ and
$z=\beta_1^\vee-\beta_3^\vee$, the pairings are
\[
\begin{array}{c|rr}
 & f & d_V\\\hline
 c&4&16\\
 z&0&0.
\end{array}
\]
Thus $\kappa_u$ is trivial on $z(F^\times)$. The preceding proof
uses the character lattice of $\mathbf T_0$, so it does not require
$c$ and $z$ to generate the central cocharacter lattice.

\subsection{The moment-support theorem}

We will use the moment-support theorem in the form stated in
\cite[Theorem~B and Corollary~C]{GS}.
Let $\mathbf A$ be a connected reductive $F$-group and
$\mathbf B\subset\mathbf A$ an algebraic subgroup. Suppose a character
of $\mathbf B(F)$ has the form
\[
 \chi=(\xi_a\circ\zeta)(\xi_m\circ\eta),
\]
where $\zeta:\mathbf B\to\mathbb G_a$ and
$\eta:\mathbf B\to\mathbb G_m$ are algebraic, $\xi_a$ is a nontrivial
unitary additive character of $F$, and $\xi_m$ is a smooth character
of $F^\times$. If an irreducible smooth admissible representation $\rho$ admits a
nonzero $(\mathbf B(F),\chi)$-period, its Whittaker support is contained
in the local closure of the coadjoint saturation of the linear span of
$p_{\mathfrak b}^{-1}(d\zeta)$. In particular, when $\zeta=0$,
\begin{equation}
 \operatorname{WO}(\rho)
   \subset\overline{\operatorname{Ad}^*(\mathbf A(F))
                         \mathfrak b^\perp(F)}^{\,F}.
 \label{mv:gs-support}
\end{equation}
We use the invariant form to identify adjoint and coadjoint spaces.
The closure in~\eqref{mv:gs-support} is in the local topology. The small-induction modulus and the passage to the smooth
contragredient are accounted for in \cite[Proposition~3.1, Theorem~3.2 and the proof of Corollary~C]{GS}.

\begin{proposition}\label{mv:moment-support}
Let $\sigma$ be an irreducible smooth admissible representation of
$\mathbf M(F)$ and let $u\in\mathbb R$. If
$\operatorname{Hom}_{\mathbf L_0(F)}(r_Q\sigma,\kappa_u)\ne0$, then
\begin{equation}
 \operatorname{WO}(\sigma)
 \subset
 \overline{\operatorname{Ad}(\mathbf M(F))
                         \mathfrak s^\perp(F)}^{\,F}.
 \label{mv:actual-support}
\end{equation}
Every Whittaker orbit of $\sigma$ then has geometric dimension at
most $60$.
\end{proposition}

\begin{proof}
By Lemma~\ref{mv:middle-character}, the nonzero functional is a period
with character $|f|_F^{7/2-u}$ on $\mathbf S(F)$. This has the required
form with $\zeta=0$, $\eta=f|_{\mathbf S}$, and
$\xi_m(t)=|t|_F^{7/2-u}$. Equation~\eqref{mv:gs-support} gives
\eqref{mv:actual-support}.

Alternatively, one can absorb the inducing character into a twist of
$\sigma$ by the ambient character
$|f|_F^{u-3/2}$. The resulting $\mathbf S(F)$-period has character
$\delta_Q^{1/2}=|D_Q|_F^{1/2}$, again a smooth character composed with
one algebraic character. Ambient algebraic characters are trivial on
every Whittaker unipotent group, so this twist preserves all
Whittaker quotients. This gives~\eqref{mv:actual-support} without
simplifying the determinant character.

By Proposition~\ref{geo:proper-incidence}, every rational nilpotent in
the local closure lies in the rational proper incidence image, whose
geometric dimension is at most $60$.
\end{proof}

\begin{theorem}\label{mv:middle-vanishing}
For every irreducible smooth admissible tempered representation
$\sigma$ of $\mathbf M(F)$ and every real $u$,
\[
 \operatorname{Hom}_{\mathbf L_0(F)}(r_Q\sigma,\kappa_u)=0.
\]
\end{theorem}

\begin{proof}
Suppose the period is nonzero. By Proposition~\ref{mv:moment-support},
every Whittaker orbit of $\sigma$ then lies in the local closure in~\eqref{mv:actual-support}. The zero orbit belongs to $\operatorname{WO}(\sigma)$
since its quotient is $\sigma$ itself. Finiteness of the rational
nilpotent orbits gives a maximal element. By
Theorem~\ref{wt:distinguished}, that maximal orbit is
$F$-distinguished. By Proposition~\ref{geo:proper-incidence}, it belongs to
$\mu_{28}(X_{28}(F))$, contradicting
Theorem~\ref{geo:small-image}.
\end{proof}

\subsection{Tempered \texorpdfstring{$F_4$}{F4}-periods}

For the open orbit, the dimension of the cotangent bundle gives a
sharper bound on the moment image.

\begin{theorem}\label{mv:f4-tempered}
Let $\mathbf M$ be the node-seven Levi of split adjoint $E_7$, and
let $\mathbf F_4\subset\mathbf M$ be its split $F_4$ subgroup. For every
irreducible smooth admissible tempered representation $\sigma$ of
$\mathbf M(F)$,
\[
 \operatorname{Hom}_{\mathbf F_4(F)}(\sigma,\mathbf1)=0.
\]
The same assertion holds when the ambient group is split semisimple
of type $E_6$, for every central isogeny type. These statements hold
for every finite extension of $\mathbb Q_p$.
\end{theorem}

\begin{proof}
The trivial character satisfies the hypotheses of
\eqref{mv:gs-support}. For a semisimple group $\mathbf E$ of type
$E_6$, the cotangent moment map is realized by
\[
 \mathbf E\times^{\mathbf F_4}\mathfrak f_4^\perp
       \longrightarrow\mathfrak e_6,
 \qquad
 \dim(\mathbf E\times^{\mathbf F_4}\mathfrak f_4^\perp)
       =2(78-52)=52.
\]
Its algebraic image closure is $\mathbf E$-stable of dimension at
most $52$. The local closure of the rational image lies in that
algebraic closed set. Every rational nilpotent orbit it contains
therefore has geometric dimension at most $52$.

For the reductive group $\mathbf M$, project
$\mathfrak m^*=\mathfrak z(\mathfrak m)^*\oplus\mathfrak e_6^*$
to the semisimple factor. The projected algebraic moment image is
the same as that of $E_6^{\mathrm{ad}}/F_4$: the center acts trivially,
and the algebraic adjoint image of $\mathbf M$ is all of
$E_6^{\mathrm{ad}}$. Nilpotent Whittaker elements have zero central
coordinate. Their geometric orbit dimension is unchanged by this
projection, so the same bound $52$ applies. This use of an algebraic
image requires no identification of rational points of central covers.

If a tempered period existed, a maximal rational Whittaker orbit
would thus have dimension at most $52$. By
Theorem~\ref{wt:distinguished} it is $F$-distinguished, whereas
Lemma~\ref{geo:small-centralizers} gives a noncentral split torus in
its triple centralizer. This contradiction proves the assertion for all the stated central
forms. The argument imposes no condition on the central character of $\sigma$.
\end{proof}

\subsection{The critical EIII periods}

Let $\mathbf E=E_6^{\mathrm{ad}}$ and let $\mathbf R$ be its split
$D_5+T_1$ Levi. The local closure in Theorem~\ref{geo:eiii-closure} controls the
character periods on $\mathbf R(F)$.

\begin{corollary}\label{mv:eiii-vanishing}
Let $\rho$ be an irreducible smooth admissible tempered
representation of $\mathbf E(F)$. For every algebraic character
$\eta:\mathbf R\to\mathbb G_m$ and every smooth character $\xi$ of
$F^\times$,
\[
 \operatorname{Hom}_{\mathbf R(F)}(\rho,\xi\circ\eta)=0.
\]
The conclusion holds for every smooth character of $\mathbf R(F)$.
\end{corollary}

\begin{proof}
For the displayed character, \eqref{mv:gs-support} confines the
Whittaker support to
$\mathcal M_{\mathrm{III},F}$. A maximal orbit is
$F$-distinguished by Theorem~\ref{wt:distinguished}, contradicting
Theorem~\ref{geo:eiii-closure}.

To treat an arbitrary smooth character, first identify the derived subgroup of
$\mathbf R$ with the embedded split $\operatorname{Spin}_{10}$.
The derived subgroup of the corresponding Levi in $E_6^{\mathrm{sc}}$
is simply connected, and the order-three ambient central kernel meets
its order-four center trivially.
The group $\operatorname{Spin}_{10}(F)$ is generated by its root
groups and is perfect. Explicitly, on a root group, choose
$a\in F^\times$ with $a^2\ne1$; every element is a commutator
$[\alpha^\vee(a),x_\alpha(b)]$ for a suitable $b$.
Thus every smooth character of $\mathbf R(F)$ is trivial on this
derived subgroup.

The quotient $\mathbf R/\mathbf R^{\mathrm{der}}$ is a split
rank-one torus. A primitive character $\eta_R$ on it admits a
cocharacter section on a split maximal torus, so its rational
quotient is $F^\times$. Every smooth character of $\mathbf R(F)$
is consequently $\xi\circ\eta_R$, and the first assertion applies.
\end{proof}

Let $\mathbf R_1,\mathbf R_2\subset\mathbf M$ be the closed-orbit
Levis. Their derived roots are obtained by deleting node one or node
six from the $E_6$ diagram, respectively. They contain
$Z(\mathbf M)$ and have two-dimensional center. Write $\varpi_i$ for
the $E_6$ fundamental weights extended to vanish on the central
cocharacter of $\mathbf M$; real multiples of these weights define
unramified positive characters.

\begin{corollary}\label{mv:eiii-actual}
Let $\sigma$ be an irreducible smooth admissible tempered
representation of $\mathbf M(F)$ whose character is trivial on the
full group $Z(\mathbf M)(F)$. Then
\[
 \operatorname{Hom}_{\mathbf R_1(F)}(\sigma,|4\varpi_1|_F)=0,
 \qquad
 \operatorname{Hom}_{\mathbf R_2(F)}(\sigma,|-4\varpi_6|_F)=0.
\]
\end{corollary}

\begin{proof}
The center of $\mathbf M$ is split of rank one. Since
$H^1(F,Z(\mathbf M))=1$, its algebraic central quotient induces
\[
 \mathbf M(F)/Z(\mathbf M)(F)=E_6^{\mathrm{ad}}(F).
\]
Thus $\sigma$ descends to an irreducible representation $\rho$ of
$E_6^{\mathrm{ad}}(F)$. Temperedness descends through
this central quotient. The image of either $\mathbf R_i$ is the
corresponding split $D_5+T_1$ Levi $\overline{\mathbf R}_i$ in
$E_6^{\mathrm{ad}}$. The kernel is again the full split group
$Z(\mathbf M)$, so the maps
$\mathbf R_i(F)\to\overline{\mathbf R}_i(F)$ are surjective.
A period whose character is trivial on this kernel is exactly the
corresponding period of $\rho$ on
$\overline{\mathbf R}_i(F)$.

In the adjoint character lattices, $\eta_1=3\varpi_1$ and
$\eta_2=3\varpi_6$ are primitive algebraic characters of these two
Levis. On the quotient, the two characters are given by
\[
 |4\varpi_1|_F=|\eta_1|_F^{4/3},\qquad
 |-4\varpi_6|_F=|\eta_2|_F^{-4/3}.
\]
Both therefore have the multiplicative character form in
\eqref{mv:gs-support}. The two split end-node Levis are rationally
conjugate by a representative of the longest Weyl element of
$E_6$. Corollary~\ref{mv:eiii-vanishing} then gives the vanishing of both
periods.
\end{proof}

\section{Periods of the \texorpdfstring{$P_7$}{P7} standard modules}
\label{pf:section}

Let $\mathbf P=\mathbf P_7=\mathbf M\mathbf N$ be the standard
maximal parabolic of $\mathbf G=E_7^{\mathrm{ad}}$ obtained by omitting
node seven. We write $G=\mathbf G(F)$, $P=\mathbf P(F)$, and
$M=\mathbf M(F)=H_0$. For an irreducible tempered representation
$\sigma$ of $M$ and a real number $u>0$, put
\[
 I_{\sigma,u}=i_P^G(\sigma|f|^u),\qquad f=2\omega_7.
\]
The normalization is $\delta_P^{1/2}=|f|^{9/2}$.
We use the ten $M$-orbits on the Freudenthal variety to filter
$I_{\sigma,u}$. The action of the nonidentity component of $H$
pairs eight of the orbits and preserves the other two, so it
suffices to compute six stabilizers and their characters. We begin
by describing rational representatives.

\subsection{Rational orbits on the Freudenthal variety}

Recall the strongly orthogonal roots $\beta_1,\beta_2,\beta_3$
of~\eqref{p:strong-roots}, whose sum is $f$.
Let $n_i$ be the usual representative of $s_{\beta_i}$ in its root
$\mathrm{SL}_2$. Write $c_i$ for the image in $G$ of the rational Cayley
matrix in the same root group from Proposition~\ref{p:actual-groups}.
In particular $c_i\mathbf P=x_{-\beta_i}(1)\mathbf P$.

\begin{proposition}\label{pf:orbits}
The $M$-orbits on $(\mathbf G/\mathbf P)(F)$ are represented by
\[
 x_{a,b,k}=\left(\prod_{i=1}^a n_i\right)
           \left(\prod_{i=a+1}^{a+k}c_i\right)\mathbf P,
 \qquad a,b,k\geq0,\quad a+b+k=3.
\]
Each geometric orbit contains precisely one $M$-orbit of rational
points. The full fixed group $H$ has six orbits, with $(a,b,k)$ and
$(b,a,k)$ identified. The open orbit is $\mathcal O_{0,0,3}$ and its
connected stabilizer is $F_4(F)$.
\end{proposition}
\begin{proof}
The rational orbit classification of Richardson--R\"ohrle--Steinberg
gives these ten $M$-orbits and their representatives
\cite[Theorems~1.2(c) and~5.3(a) and Example~3.11]{RRS}.
For the stabilizer calculations, it will be useful to describe
these orbits in terms of the Albert algebra. The opposite radical $\overline{\mathbf N}$ is
abelian. As an $\mathbf M$-module it is dual to the split Albert
module $J\simeq\mathfrak n_7$ of Section~\ref{ti:section}, with the
full norm-similarity action. The trace form identifies the dual with
the vector space $J$, with the action twisted by the
involution~\eqref{ti:ge6-involution}. The rank strata are therefore
those of $J$, and we use the notation $J$ for the dual below.

The ordinary parabolic Bruhat decomposition of
$\mathbf G/\mathbf P$ has four $\overline{\mathbf P}$-orbits. Indeed,
the 56 weights of the minuscule representation divide under $W(E_6)$
into orbits of sizes $1,27,27,1$, represented by
$w_a\omega_7$, where $w_a=\prod_{i=1}^a s_{\beta_i}$.
Set
\[
 \mathbf Q_a=\mathbf M\cap w_a\mathbf P w_a^{-1},\qquad
 V_a=\overline{\mathbf N}/
       (\overline{\mathbf N}\cap w_a\mathbf P w_a^{-1}).
\]
Root subgroup factorization gives an $F$-isomorphism of each cell with
\begin{equation}\label{pf:cells}
 \mathbf M\times^{\mathbf Q_a}V_a.
\end{equation}
The four base dimensions are $0,16,16,0$, and the fiber dimensions
are $27,10,1,0$. The weights of the fiber are precisely
\[
 \{\gamma\in\Phi(E_7):\gamma_7<0,\ (w_a\gamma)_7<0\}.
\]
For the middle two cells, the reductive Levi of $\mathbf Q_a$ has
derived type $D_5$. Its representations on $V_1$ and $V_2$ are the
quadratic vector representation and a nontrivial line character.
The radicals of $\mathbf Q_a$ act trivially: the sum of a radical root
and a fiber weight is never another fiber weight. This proves
triviality on Lie algebras, hence on the unipotent groups in
characteristic zero.

We record the lattice calculation that identifies the rational
quadratic action. The ten weights of $V_1$ have first coordinate zero.
On coordinates $2,\ldots,7$, the first six in lexicographic order form
the matrix
\[
 A_1=\begin{pmatrix}
 -1&-1&-2&-2&-2&-1\\
 -1&-1&-2&-2&-1&-1\\
 -1&-1&-2&-1&-1&-1\\
 -1&-1&-1&-1&-1&-1\\
 -1&0&-1&-1&-1&-1\\
 0&-1&-1&-1&-1&-1
 \end{pmatrix},\qquad \det A_1=1.
\]
They therefore span the direct summand
$\mathbb Z\alpha_2+\cdots+\mathbb Z\alpha_7$ of $Q(E_7)$.
The kernel of the reductive action is a connected split torus of
dimension one. The image is $\mathrm{GSO}_{10}$, since the derived image
is $\mathrm{SO}_{10}$ and the scalar character is nontrivial.
Hilbert 90 gives surjectivity on rational points. In particular,
the acting group on this fiber is the full $\mathrm{GSO}_{10}(F)$.
The weight of $V_2$ is $-\beta_3$, which is primitive, so its rational
image is all of $F^\times$.

In the Albert fiber $V_0=J$, every rank stratum is a single rational orbit.
For rank one, the projectivization is the split minuscule Cayley
plane. The group $E_6^{\mathrm{sc}}(F)$ acts transitively on its rational points,
and the primitive highest-weight character supplies all nonzero
rational scalings. For rank two, the adjoint $x^\#$ is nonzero of
rank one. Move its line to $Fe_3$, for a standard idempotent $e_3$.
The identity $x\circ x^\#=N(x)1$
\cite[pp.~122--123, Lemma~5.2.1(ii)]{SpringerVeldkamp},
where their $x\times x$ is $x^\#$, gives $x\circ e_3=0$ since $N(x)=0$.
Thus $x$ lies in the ten-dimensional zero Peirce space of $e_3$,
where its quadratic norm is nonzero.

The weights of this Peirce representation are the roots $\gamma$
with $\gamma_7=-1$ and $\langle\gamma,\beta_3^\vee\rangle=0$.
The latter equation is $\gamma_6=2\gamma_7$. On coordinates
$1,2,3,4,5,7$, six of these weights give
\[
 A_2=\begin{pmatrix}
 -2&-2&-3&-4&-3&-1\\
 -1&-2&-3&-4&-3&-1\\
 -1&-2&-2&-4&-3&-1\\
 -1&-2&-2&-3&-3&-1\\
 -1&-2&-2&-3&-2&-1\\
 -1&-1&-2&-3&-3&-1
 \end{pmatrix},\qquad \det A_2=-1.
\]
Their span is therefore the full saturated hyperplane
$\gamma_6=2\gamma_7$. As above, the effective rational group is the
full $\mathrm{GSO}_{10}(F)$. Its similitude character is surjective,
as is seen from $\operatorname{diag}(tI_5,I_5)$ in a hyperbolic basis.
Witt's theorem gives transitivity on vectors of a fixed nonzero norm.
If the required isometry has determinant $-1$, compose it with a
reflection in the nondegenerate orthogonal complement of the target
vector. Thus the connected similitude group acts transitively
on the vectors of nonzero norm, proving the rank-two assertion.

For rank three, the geometric stabilizer of a chosen invertible Albert
element is split $F_4$. Rational transitivity follows from $H^1(F,F_4)=1$.

The quadratic fiber has three rational orbits: zero, nonzero
isotropic vectors, and vectors of nonzero norm. Transitivity in the
last class was just proved; the isotropic class follows from Witt's
theorem, a determinant correction, and a hyperbolic scaling torus.
The line has two orbits and the zero fiber has one. The action
on each base in \eqref{pf:cells} is transitive over the base field. This gives $4+3+2+1=10$
orbits, represented by the displayed frame elements.

The additional fixed-group component interchanges zero and infinity in
each of the three root $\mathbb P^1$ coordinates and fixes the
coordinate one. It sends $(a,b,k)$ to $(b,a,k)$, giving six full-group
orbits.
\end{proof}

\subsection{The inducing stabilizers}

For a frame representative $g=g_{a,b,k}$, put
\[
 \theta_{a,b,k}=\operatorname{Int}(g^{-1})\theta\operatorname{Int}(g),
 \qquad
 \mathbf S_{a,b,k}=\mathbf P\cap
                  (\mathbf G^{\theta_{a,b,k}})^\circ.
\]
Write $S_g=P\cap g^{-1}H_0g$ for the stabilizer in inducing
coordinates. The element $r$ of \eqref{p:r-element} exchanges $a$
and $b$ and normalizes $H_0$. Thus
\[
 S_{rg}=P\cap g^{-1}r^{-1}H_0rg=S_g,
\]
with the same inducing fiber and modulus. Replacing $rg$ by
$hrgp$, for $h\in H_0$ and $p\in P$, transports these data by
$p^{-1}$. The orbit periods in \eqref{pf:frobenius} are therefore
isomorphic for $(a,b,k)$ and $(b,a,k)$. We may therefore compute the six types with $a\le b$, while using
all ten orbits in the filtration.

For the frame representative above, write
$w_c=\prod_{i=a+1}^{a+k}s_{\beta_i}$. On roots, the conjugated
involution has Weyl part $w_c$. On a root fixed by $w_c$, its sign is
$(-1)^{(w_a\alpha)_7}$. These formulas follow in the three commuting
root $\mathrm{SL}_2$ groups: a Cayley coordinate changes the toral
involution into the corresponding reflection, and a preceding Weyl
coordinate replaces $\alpha_7$ by $(w_a\alpha)_7$.

\begin{lemma}\label{pf:jacquet-fibers}
Suppose $k=1$ or $k=2$. Let $\mathbf Q_{a,k}=\mathbf L_{a,k}\mathbf V_{a,k}$
be the parabolic of $\mathbf M$ defined by
\[
 \Phi(\mathbf Q_{a,k})=
 \{\alpha\in\Phi(\mathbf M):(w_c\alpha)_7\geq0\}.
\]
Its Levi has derived type $D_5$, and $\dim\mathbf V_{a,k}=16$.
The image of $R_u(\mathbf S_{a,b,k})(F)$ in $M$ is exactly
$\mathbf V_{a,k}(F)$. Consequently the orbit period factors through
the entire Jacquet module of $\sigma$ for this parabolic.
\end{lemma}
\begin{proof}
The functional $\alpha\mapsto(w_c\alpha)_7$ is pairing with the
rational cocharacter $w_c\lambda$, so it defines a parabolic. Its zero
roots form $D_5$, and the positive roots form its sixteen-dimensional
half-spin radical. If $\alpha$ is a radical root, then
$\alpha_7=0$ and $\beta=w_c\alpha$ has $\beta_7=1$.
The fixed Lie algebra contains
\[
 Y_\alpha=X_\alpha+c_\alpha X_\beta,
 \qquad c_\alpha\in F^\times.
\]
This vector lies in the radical of the intersection of $\mathbf P$
and $\theta_{a,b,k}(\mathbf P)$, hence in
$\operatorname{Lie}R_u(\mathbf S_{a,b,k})$. Its Levi projection is
$X_\alpha$. The exponential map for characteristic-zero unipotent
groups is defined over $F$ and commutes with homomorphisms. Therefore
$\exp(tY_\alpha)$ projects to $x_\alpha(t)$ for every $t\in F$.
These root subgroups generate $\mathbf V_{a,k}(F)$; the reverse
inclusion follows from the same nonnegative-root test.

The inducing character and all modular characters are trivial on
these unipotent groups. Smooth coinvariants by a $p$-adic unipotent
group are exact over $\mathbb C$, by compact averaging and filtered
unions. It follows that the inducing fiber is the full Jacquet quotient
$\sigma_{\mathbf V_{a,k}(F)}$ with the normalized Jacquet twist.
\end{proof}

For $k=0$, the inducing projection is the whole $\mathbf M$ when
$a=0,3$. When $a=1,2$, it is a reductive Levi $\mathbf R_1$ or
$\mathbf R_2$ of type $D_5$, with two-dimensional center; the radical
of the stabilizer projects trivially. The fixed roots are precisely
the $E_6$ roots with coefficient zero at node one or node six,
respectively. We write $R_i=\mathbf R_i(F)$. For $k=3$, the inducing
stabilizer is $F_4$.

In the middle case $(1,1,1)$, the reductive inducing image is the
connected group $\mathbf L_0$ with torus
$\mathbf T_0=\ker\beta_2$ and roots generated by
$\alpha_2,\alpha_3,\alpha_4,\alpha_5$. Its derived type is $D_4$.
It is connected because it is the inverse image of the connected
stabilizer of a nonzero isotropic vector in the quadratic fiber under
a map with connected torus and unipotent kernel. Write
$L_0=\mathbf L_0(F)$ and $Q=\mathbf Q_{1,1}(F)$. The center of
$\mathbf L_0$ is a split torus of dimension two. Indeed, after
quotienting the character lattice by the $D_4$ roots, the relation
imposed by $\beta_2$ is
$2\alpha_6+\alpha_7=0$, which is primitive.

\subsection{Stabilizer characters}

We use the unnormalized compact-induction identity
\begin{equation}\label{pf:frobenius}
 \operatorname{Hom}_{H_0}(\mathrm{cInd}_{S}^{H_0}W,1)
 =\operatorname{Hom}_{S}(W,\delta_S).
\end{equation}
Here $H_0$ is unimodular. Changing variables in Haar measure on $S$ gives the modulus on the right. With
$r_Q\sigma=\delta_Q^{-1/2}\sigma_V$, passage to the normalized
Jacquet module contributes the additional factor $\delta_Q^{1/2}$.

For the three Jacquet types with $a\leq b$ set
\[
 c_{a,k}=2\lambda-\sum_{i=a+1}^{a+k}\beta_i^\vee.
\]
This cocharacter is fixed by $w_c$, centralizes the inducing $D_5$
Levi, and has weight one on its radical. In the following table
the entry for $f$ is its pairing with $c_{a,k}$, and each modulus
is recorded by its exponent of $|t|$ on $c_{a,k}(t)$.
\begin{equation}\label{pf:moduli-table}
\begin{array}{c|r|r|r|r}
 (a,b,k)& f(c_{a,k})&\delta_P^{1/2}(c_{a,k})&
             \delta_{Q_{a,k}}^{1/2}(c_{a,k})&\delta_{S_{a,b,k}}(c_{a,k})\\\hline
 (0,2,1)&4&18&8&16\\
 (0,1,2)&2&9&8&16\\
 (1,1,1)&4&18&8&32
\end{array}
\end{equation}
The sixteen radical roots of $\mathbf Q_{a,k}$ contribute
$16/2=8$ to the exponent of $\delta_{Q_{a,k}}^{1/2}$. A root in
$\mathbf N\cap w_c\mathbf N$ has weight two. The fixed subspace of
this intersection is zero in the first two rows and has dimension
eight for $(1,1,1)$. Thus the stabilizer modulus has exponent
$16$, respectively $16+2\cdot8=32$. Finally
$f(c_{a,k})=6-2k$, and $\delta_P=|f|^9$, giving the other columns.

For the orbit $(1,1,1)$, we need the character on both central directions. Its two radical determinant characters are
\[
 d_V=(8,0,4,0,-4,-8,0),\qquad
 d_K=(8,8,12,16,12,8,8).
\]
Here $d_V$ is the sum of the sixteen roots in the inducing radical,
and $d_K$ is the determinant of the eight-dimensional kernel of its
projection. These sums can be read directly from the root description:
the eight kernel weights are
\[
\begin{pmatrix}
1&0&1&1&1&1&1\\
1&1&1&1&1&1&1\\
1&1&1&2&1&1&1\\
1&1&1&2&2&1&1\\
1&1&2&2&1&1&1\\
1&1&2&2&2&1&1\\
1&1&2&3&2&1&1\\
1&2&2&3&2&1&1
\end{pmatrix},
\]
and the sixteen inducing radical roots divide into eight with first
coordinate zero and eight with first coordinate one. Their sums are
$(0,-4,-4,-8,-8,-8,0)$ and $(8,4,8,8,4,0,0)$, respectively.
It follows that
\begin{equation}\label{pf:middle-character}
 d_V/2+d_K-(u+9/2)f=(3/2-u)f-10\beta_2.
\end{equation}
On $\mathbf T_0=\ker\beta_2$, this is $(3/2-u)f$. Consequently the period in the middle case is
\[
 \operatorname{Hom}_{L_0}(r_Q\sigma,\kappa_u),
 \qquad \kappa_u=|f|^{3/2-u}|_{L_0},
\]
as in Lemma~\ref{mv:middle-character}. In particular the character
is trivial on the second central cocharacter
$\beta_1^\vee-\beta_3^\vee$.

For the EIII representative $(1,2,0)$, the sixteen fixed radical
roots have determinant character
\[
 d_1=(16,20,28,40,32,24,16).
\]
Its pairing with $\lambda$ is sixteen. Since
$f(\lambda(t))=t^3$, central compatibility is
\[
 \omega_\sigma(\lambda(t))|t|^{3u-5/2}=1.
\]
The central character of tempered $\sigma$ is unitary. This identity
can hold at $u>0$ only when $u=5/6$ and
$\omega_\sigma|_{Z(\mathbf M)(F)}=1$.

Write $\varpi_i$ for the $E_6$ fundamental weights extended to vanish
on $\lambda$. At the critical parameter the target character on $R_1$
has weight $d_1-\frac{16}{3}f=4\varpi_1$.

To express the other orbit in $R_2$ coordinates, take $rg_{1,2,0}\dot w^{-1}$ as its
representative, where $\dot w\in M$ represents the longest Weyl
element of $E_6$. Its inducing projection is
$\dot w R_1\dot w^{-1}=R_2$. The determinant character is thus
$d_2=w d_1=(8,12,16,24,20,16,16)$. At any $u$ the target weights
are $d_i-(u+9/2)f$ on $R_i$. Since $w$ fixes $f$ and sends
$\varpi_1$ to $-\varpi_6$, the second weight at $u=5/6$ is
$-4\varpi_6$. The residual spaces at this parameter are
\[
 D_+(\sigma)=\operatorname{Hom}_{R_1}(\sigma,|4\varpi_1|),
 \qquad
 D_-(\sigma)=\operatorname{Hom}_{R_2}(\sigma,|-4\varpi_6|).
\]

We summarize the six calculations for all ten rational orbits.
In the Jacquet rows, $c=c_{a,k}$ for the representative with $a\le b$,
and $\eta$ is an exponent of the normalized Jacquet module.
We write $|\eta(c(t))|=|t|^{\operatorname{Re}\eta(c)}$.
The last column lists the period spaces not ruled out by the
central-character and Jacquet-exponent conditions.
\begin{equation}\label{pf:period-table}
\begin{array}{c|l|l}
 \text{orbits }(a,b,k)&\text{necessary condition}&\text{remaining period}\\\hline
 (0,3,0),(3,0,0)&
 \omega_\sigma(\lambda(t))|t|^{27/2+3u}=1&0\quad(u>0)\\
 (1,2,0),(2,1,0)&
 u=5/6,\ \omega_\sigma|_{Z(\mathbf M)(F)}=1&D_+(\sigma),D_-(\sigma)\\
 (0,2,1),(2,0,1)&\operatorname{Re}\eta(c)=-10-4u&0\\
 (0,1,2),(1,0,2)&\operatorname{Re}\eta(c)=-1-2u&0\\
 (1,1,1)&\eta(c(t))=|t|^{6-4u}&
 \operatorname{Hom}_{L_0}(r_Q\sigma,\kappa_u)\\
 (0,0,3)&\text{none (open orbit)}&\operatorname{Hom}_{F_4(F)}(\sigma,1)
\end{array}
\end{equation}
For the four Jacquet orbits with $a\ne b$, Casselman's tempered criterion
gives $|\eta(c(\varpi))|\leq1$ when $c(\varpi)$ contracts the radical;
see \cite[\S I.3 and Proposition~III.2.2]{Waldspurger}. Thus
$\operatorname{Re}\eta(c)\geq0$. Subtracting the inducing and Jacquet
normalizations from the stabilizer modulus in
\eqref{pf:moduli-table} gives $-10-4u$ or $-1-2u$, both negative.
The calculation applies on every generalized exponent space of the
full Jacquet module. The two endpoint orbits in the first row are
excluded by unitarity of the central character.

\subsection{Vanishing on the entire standard module}

\begin{theorem}\label{pf:vanishing}
Let $F$ be a finite extension of $\mathbb Q_p$ and let $\sigma$ be
an irreducible tempered representation of $M=\mathrm{GE}_6(F)$.
For every real $u>0$,
\[
 \operatorname{Hom}_{H_0}(I_{\sigma,u},1)
 =\operatorname{Hom}_{H}(I_{\sigma,u},1)=0.
\]
The same conclusion holds for every quotient of $I_{\sigma,u}$,
including its irreducible Langlands quotient.
\end{theorem}
\begin{proof}
By Proposition~\ref{pf:orbits}, restriction of the inducing bundle to
$(\mathbf G/\mathbf P)(F)$ has a finite filtration by the ten rational
orbits. The corresponding successive quotients are compactly supported
locally constant sections on those orbits, hence the compact inductions
in \eqref{pf:frobenius} with their specified inducing fibers.

The calculations in \eqref{pf:period-table} exclude the periods
from the endpoint orbits and the four nonmiddle Jacquet terms.
The open and middle terms vanish by
Theorem~\ref{mv:f4-tempered} and Theorem~\ref{mv:middle-vanishing},
respectively. At $u=5/6$, if the full central
character is trivial, the two additional closed terms vanish by
Corollary~\ref{mv:eiii-actual}. Those terms are already excluded by
the scalar condition at every other positive parameter.
Thus no successive quotient of the filtration admits a nonzero
$H_0$-invariant linear form.

For a short exact sequence $0\to U\to V\to W\to0$, left exactness
gives
\[
 0\longrightarrow\operatorname{Hom}_{H_0}(W,1)
 \longrightarrow\operatorname{Hom}_{H_0}(V,1)
 \longrightarrow\operatorname{Hom}_{H_0}(U,1).
\]
Induction on the finite filtration proves the first vanishing.
The inclusion $H_0\subset H$ proves the second. Finally, a quotient
map $I_{\sigma,u}\twoheadrightarrow\pi$ induces an injection
\[
 \operatorname{Hom}_{J}(\pi,1)
 \lhook\joinrel\longrightarrow\operatorname{Hom}_{J}(I_{\sigma,u},1)
 \qquad(J=H_0,H),
\]
which proves the quotient assertion.
\end{proof}

\section{Multiplicity one for split adjoint EVII}
\label{ec:section}

For $J=H_0,H$, Theorem~\ref{gd:gp2} gives
\begin{equation}\label{ec:product}
 m_J(\pi)m_J(\pi^\vee)\leq1
\end{equation}
for every irreducible admissible $\pi$ of $G$.
For tempered representations, unitarity equates the two multiplicities.
The Langlands classification allows us to handle the nontempered
representations in two cases. When the derived group of the inducing
Levi has only factors of types $A$ and $D$, we prove self-duality.
The remaining Levi is covered by Theorem~\ref{pf:vanishing}.

\subsection{The proper Levi subgroups}

We recall the Levi description used in \cite[\S8.1]{GeFive}.

\begin{lemma}\label{ec:levis}
Every standard Levi subgroup of $\mathbf G=E_7^{\mathrm{ad}}$ has
connected split center. Except for the maximal Levi $\mathbf M_7$,
every proper standard Levi has all its simple derived factors of type
$A$ or $D$.
\end{lemma}
\begin{proof}
If $I$ is its set of simple roots, the center has character group
\[
 X^*(Z(\mathbf L_I))=Q(E_7)/\mathbb Z I.
\]
The simple roots are a basis of $Q(E_7)$, so this quotient is free.
Its Galois action is trivial, so the center is connected and split.
Deleting one node from the diagram gives
\[
\begin{array}{c|c}
 \text{omitted node}&\text{derived type}\\\hline
 1&D_6\\
 2&A_6\\
 3&A_5+A_1\\
 4&A_3+A_2+A_1\\
 5&A_4+A_2\\
 6&D_5+A_1\\
 7&E_6
\end{array}
\]
Every smaller proper subset of nodes has only $A$ and $D$ components.
Indeed, a connected exceptional subdiagram would have to contain the
branch node four and arms of lengths at least $1,2,2$. The unique
proper subset with that property is the six-node $E_6$ on
$\{1,2,3,4,5,6\}$.
\end{proof}

A Chevalley automorphism of a split reductive group is an $F$-rational
automorphism acting by inversion on a chosen split maximal torus.
It preserves the standard Levis and interchanges standard parabolics
with their opposites.

The following duality lemma is \cite[Proposition~8.2]{GeFive}.
We recall the proof, in which the connected center allows rational
conjugacy to be lifted from the adjoint quotient.

\begin{lemma}\label{gp:classicalduality}
Let $\mathbf L$ be a split connected reductive $F$-group
whose center is connected and whose adjoint simple factors
have types $A$ or $D$. Let $C_{\mathbf L}$ be a Chevalley
automorphism. Every irreducible smooth admissible
representation $\delta$ of $L=\mathbf L(F)$ satisfies
\[
                    \delta^{C_{\mathbf L}}\simeq\delta^\vee.
\]
\end{lemma}

\begin{proof}
We prove that $C_{\mathbf L}(g)$ and $g^{-1}$ are rationally
conjugate on a dense open set of regular semisimple elements.
First consider an adjoint factor.

For type $A_{n-1}$, lift an element of
$\operatorname{PGL}_n(F)$ to $\operatorname{GL}_n(F)$.
The lift exists because the kernel is $\mathbb G_m$ and
$H^1(F,\mathbb G_m)=1$. A rational matrix is similar over
$F$ to its transpose: its rational canonical form and that
of its transpose agree. Hence inverse transpose is rationally
conjugate to inverse.

For type $D_n$, use the rationally surjective map
$\operatorname{GSO}_{2n}(F)\to\operatorname{PSO}_{2n}(F)$,
again with split scalar kernel. In the hyperbolic model put
\[
 J=\begin{pmatrix}0&I_n\\ I_n&0\end{pmatrix}.
\]
Choose a lift $g$ with separable characteristic polynomial and
similitude factor $\mu$, away from the closed locus where
an eigenvalue is fixed by $a\mapsto\mu/a$. Then
$A=F[g]$ is an \'etale algebra of dimension $2n$. The adjoint
involution of the symmetric form preserves $A$ and satisfies
$\bar g=\mu g^{-1}$. The defining vector space is a rank-one
$A$-module and can be identified with $A$. Its form has the
shape
\[
 B(v,w)=\operatorname{Tr}_{A/F}(d v\bar w),
 \qquad d\in A^\times,\quad\bar d=d.
\]
Indeed, the identity
$B(av,w)=B(v,\bar a w)$ and the nondegenerate trace pairing
first give this expression; symmetry gives $\bar d=d$.

The involution $k(v)=\bar v$ is an isometry. After extending
scalars, the involution of $A$ exchanges $n$ pairs of
idempotents, so its positive and negative eigenspaces each
have dimension $n$, and $\det k=(-1)^n$. The matrix $J$ is
also an isometry with determinant $(-1)^n$. Thus
$h=Jk\in\operatorname{SO}_{2n}(F)$. Since
$kgk^{-1}=\mu g^{-1}$ and
$g^{\mathsf t}=\mu Jg^{-1}J$, we obtain
\[
 hgh^{-1}=g^{\mathsf t},\qquad
 hg^{-1}h^{-1}=g^{-\mathsf t}.
\]
The determinant condition places the conjugator in the
connected special orthogonal group. Passing to the adjoint
quotient proves the required rational conjugacy.

On a split adjoint group, any two automorphisms inverting the
same split torus differ by a rational inner automorphism.
Their quotient fixes the torus pointwise and scales the
simple root groups; these scalars are the values of a unique
rational element of the adjoint torus. The preceding
calculations therefore apply to the automorphism induced by
$C_{\mathbf L}$, and to products of adjoint factors.

To lift rational conjugacy to $\mathbf L$, work on the dense open
set where the adjoint centralizers are connected. The elements
$C_{\mathbf L}(g)$ and $g^{-1}$ are geometrically conjugate,
since over $\overline F$ one may conjugate a maximal torus
containing $g$ to the chosen split torus. The centralizer tori fit
into the exact sequence
\[
 1\longrightarrow Z(\mathbf L)\longrightarrow\mathbf S
       \longrightarrow\mathbf S_{\mathrm{ad}}\longrightarrow1.
\]
Choose a geometric conjugator. The obstruction to choosing it over the base field lies in $H^1(F,\mathbf S)$. Its image in
$H^1(F,\mathbf S_{\mathrm{ad}})$ is trivial by the preceding
adjoint calculation. Because $Z(\mathbf L)$ is a split torus,
$H^1(F,Z(\mathbf L))=1$, so that the map
$H^1(F,\mathbf S)\to H^1(F,\mathbf S_{\mathrm{ad}})$ is
injective. The obstruction is zero. For the analogous lifting argument
for general spin groups, see
\cite[Lemmas~3.2--3.3 and equation~(3.5)]{MondalNadimpalli}.

For an irreducible admissible $\delta$ this gives
\[
 \Theta_{\delta^{C_{\mathbf L}}}(g)
   =\Theta_\delta(C_{\mathbf L}(g))
   =\Theta_\delta(g^{-1})=\Theta_{\delta^\vee}(g)
\]
on the dense open set just described. Since the characters are
locally constant on the regular semisimple locus, they agree
on that entire locus. Their locally integrable character
distributions agree, and irreducible admissible representations
are determined by their distribution characters
\cite[Corollary~2.3.2]{CasselmanAdmissible}.
\end{proof}

We apply the lemma to the inducing representation, following
\cite[Proposition~8.1 and \S8.1]{GeFive}.

\begin{proposition}\label{ec:selfdual}
Let $\pi$ have positive Langlands data $(P'=L'U',\rho,\nu)$, with
$P'$ proper and $\mathbf L'\ne\mathbf M_7$. Then
$\pi^\vee\simeq\pi$.
\end{proposition}
\begin{proof}
Choose a rational representative $n_0$ of $w_0(E_7)=-1$.
It normalizes every standard Levi, interchanges each standard
parabolic with its opposite, and acts by inversion on the split
maximal torus. By Lemma~\ref{ec:levis} and
Lemma~\ref{gp:classicalduality},
\[
 (\rho^\vee)^{\operatorname{Int}(n_0)}\simeq\rho.
\]
Opposite-standard-module duality gives
\begin{equation}\label{ec:quotient-duality}
 \bigl(J_{P'}^G(\rho e^\nu)\bigr)^\vee
 \simeq J_{P'}^G\bigl((\rho^\vee)^{\operatorname{Int}(n_0)}e^\nu\bigr).
\end{equation}
Indeed, the unique irreducible quotient embeds in
$i_{\overline{P'}}^G(\rho e^\nu)$ by
\cite[Corollary~3.2(ii)]{Konno}. Exact smooth duality then gives a
quotient of $i_{\overline{P'}}^G(\rho^\vee e^{-\nu})$ onto
$\pi^\vee$. Conjugation by $n_0$ takes this to the positive standard
module on the right of \eqref{ec:quotient-duality}. The uniqueness of the
irreducible quotient gives~\eqref{ec:quotient-duality} even at
reducibility parameters. Substituting the isomorphism for the
inducing representation yields $\pi^\vee\simeq\pi$.
\end{proof}

\subsection{The individual multiplicity bound}

\begin{theorem}\label{ec:gp1}
Let $F$ be any finite extension of $\mathbb Q_p$, let
$G=E_7^{\mathrm{ad}}(F)$ be split, and let $H_0$ and $H$ be the
connected and full fixed groups of its EVII involution. For every
irreducible smooth admissible complex representation $\pi$ of $G$,
\[
 \dim\operatorname{Hom}_{H_0}(\pi,1)\leq1,
 \qquad
 \dim\operatorname{Hom}_{H}(\pi,1)\leq1.
\]
Moreover, both spaces are zero whenever the positive Langlands data
of $\pi$ have maximal Levi $M_7$ and positive parameter.
\end{theorem}
\begin{proof}
First suppose that $\pi$ is tempered. It is unitarizable. An invariant
positive Hermitian form identifies its smooth contragredient with its
conjugate representation:
\[
 \pi^\vee\simeq\overline\pi.
\]
Complex conjugation gives an antilinear bijection between the two
spaces of invariant functionals, so
$m_J(\pi^\vee)=m_J(\pi)$ for $J=H_0,H$.
Equation~\eqref{ec:product} therefore gives $m_J(\pi)^2\leq1$.

For general $\pi$, the Langlands classification
\cite[Theorem~3.5]{Konno} realizes it as the unique irreducible quotient of
$i_{P'}^G(\rho e^\nu)$, where $\rho$ is irreducible tempered and
$\nu$ is strictly positive for $P'$. If $P'=G$, the parameter is
zero because $G$ is semisimple, so $\pi$ is tempered and the first case applies.
If $P'$ is proper and its Levi is different from $M_7$,
Proposition~\ref{ec:selfdual} gives $\pi^\vee\simeq\pi$.
Equation~\eqref{ec:product} again gives the individual bound.

It remains to consider the Levi $M_7$. Its positive real character
space is generated by $f$, so the standard module has the form
$i_{P_7}^G(\sigma|f|^u)$ with $u>0$ and $\sigma$ irreducible tempered
on $M_7$. By Theorem~\ref{pf:vanishing}, both the
$H_0$- and $H$-period spaces of the standard module vanish. Since pulling
back along its quotient map embeds the corresponding period spaces of $\pi$,
they also vanish.
These cases exhaust the Langlands classification and prove the theorem.
\end{proof}

\section{Multiplicity one for \texorpdfstring{$\mathrm{GE}_6/F_4$}{GE6/F4}}
\label{sec:ge6-gp1}
\label{op:section}

The open orbit of Section~\ref{pf:section} now allows us to pass in
the opposite direction, from EVII to EIV. We extend an $F_4$-period on
$\sigma$ to an EVII period, choosing the parameter so that the induced
representation is irreducible. Here we use the connected fixed
subgroup: the full fixed subgroup has a larger open-orbit stabilizer.

\begin{theorem}\label{gp:ge6}\label{op:transfer}\label{op:up}
Let $F$ be a finite extension of $\mathbb Q_p$, let
$M=\mathrm{GE}_6(F)$ be the node-seven Levi, and let
$K=\mathbf F_4(F)$ be the subgroup fixed in
Section~\ref{ti:section}. For every irreducible smooth admissible
representation $\sigma$ of $M$,
\[
             \dim_{\mathbb C}\operatorname{Hom}_{K}(\sigma,\mathbf1)\leq1.
\]
\end{theorem}

\begin{proof}
Write $\mathbf P=\mathbf P_7=\mathbf M\mathbf N$ and use
the Cayley element $d=q(c)$ of Proposition~\ref{p:actual-groups}.
Set $\theta'=\operatorname{Int}(d^{-1})\theta\operatorname{Int}(d)$
and $\mathbf H'_0=d^{-1}\mathbf H_0d$.
On the split torus, the conjugated involution has Weyl part
$w=s_{\beta_1}s_{\beta_2}s_{\beta_3}$. Since
$\langle\beta_i,\lambda\rangle=1$ and
$\sum_i\beta_i^\vee=2\lambda$, one has $w\lambda=-\lambda$.
Consequently $\theta'(\mathbf P)=\overline{\mathbf P}$ and
$\mathbf P\cap\theta'(\mathbf P)=\mathbf M$. The torus
$q(\mathbf A_0)$ in~\eqref{p:cartan-tori} is maximal
$\theta'$-split. It contains $\lambda(\mathbb G_m)$, since the
image of the sum of the three coroots is $2\lambda$. Thus
$\mathbf P$ is a $\theta'$-parabolic in the sense of
\cite[\S2.4]{BlancDelorme}.

We first determine the stabilizer of the rational open double coset
$H'_0P$. From the root matrices we obtain $d=xu$ with
$x=\prod_i x_{-\beta_i}(1)\in\overline N$ and
$u=\prod_i x_{\beta_i}(-1/2)\in N$.
In the opposite big cell, let
$\mathbf K_x=\operatorname{Stab}_{\mathbf M}(x)$.
The equality $\mathfrak g=\mathfrak p+\theta'(\mathfrak p)$
implies $\mathfrak g=\mathfrak p+\mathfrak h'_0$. Indeed, for
$Y\in\theta'(\mathfrak p)$, write
$Y=(Y+\theta'(Y))-\theta'(Y)$. This proves that $H'_0P$
is open over $F$ and that $\mathbf M\cdot x\mathbf P$
is geometrically open.

The opposite radical is the dual Albert module. Using the trace
pairing, we may express the dual action through the involution
$m\mapsto(m^*)^{-1}$ of~\eqref{ti:ge6-involution}, with multiplier
$f(m)^{-1}$. A norm similarity fixing $1_J$ is a norm isometry,
so the stabilizer of $1_J$ for the original action is $\mathbf F_4$.
The involution fixes $\mathbf F_4$ pointwise by~\eqref{ti:ge6-fixed},
and hence the dual action has the same stabilizer.
The orbit of $1_J$ has dimension $79-52=27$,
so it is the same geometric open orbit. Since
$H^1(F,\mathbf F_4)=1$ \cite[Theorem~6.5]{GPrasad}, the open
orbit has a single rational $M$-orbit. Thus $\mathbf K_x$ is
$M$-conjugate to the specified $\mathbf F_4$.

Since $\mathbf H_0=\mathbf M$, we can express the stabilizer in inducing
coordinates as
\[
 \mathbf P\cap\mathbf H'_0
   =d^{-1}\mathbf K_xd=u^{-1}\mathbf K_xu
   \subseteq\mathbf P\cap\theta'(\mathbf P)=\mathbf M.
\]
By definition, $x$ commutes with its stabilizer $\mathbf K_x$. The Levi projection $\mathbf P\to\mathbf M$ gives $\mathbf P\cap\mathbf H'_0=\mathbf K_x$, an algebraic
equality and hence an equality on $F$-points. The element
$d t_0d^{-1}=r$ lies in the other component of
$\mathbf G^\theta$ by~\eqref{p:r-element}. The full fixed group for
$\theta'$ meets $\mathbf M$ in
$\mathbf K_x\times\langle t_0\rangle$, while the connected group
used here meets it in $\mathbf K_x$.

On $X^*(\mathbf M)=\mathbb Z f$, $\theta'$ acts by inversion,
as follows by restricting to the center and using
$f(\lambda(t))=t^3$. Thus the connected anti-invariant unramified
character torus is the full one-dimensional torus
$\{\,|f|^s:s\in\mathbb C\,\}$.
Its characters and $\delta_P^{1/2}=|f|^{9/2}$ are trivial on
$K_x=\mathbf K_x(F)$. Blanc--Delorme's theorem applies to
$H'_0=(\mathbf G^{\theta'})^\circ(F)$, an open algebraic subgroup
of the fixed group, and to $\sigma$, which is admissible and of
finite type because any nonzero vector generates it.

For unnormalized induction, Blanc and Delorme
\cite[Theorems~2.7 and~2.8(ii)--(iii)]{BlancDelorme}
show that restriction of invariant functionals to the union of the rational
open double cosets is an isomorphism for parameters in a nonempty
Zariski open set. The summand corresponding to the identity coset is $\operatorname{Hom}_{K_x}(\sigma,\mathbf1)$.
To pass to normalized induction, take the unnormalized parameter
to be $|f|^{s+9/2}$. Translation by the half-modulus preserves nonempty
Zariski open sets, so for $s$ in the resulting parameter set we obtain
an injection
\begin{equation}\label{op:injection}
 \operatorname{Hom}_{K_x}(\sigma,\mathbf1)
 \lhook\joinrel\longrightarrow
 \operatorname{Hom}_{H'_0}
     \bigl(i_P^G(\sigma|f|^s),\mathbf1\bigr).
\end{equation}

By \cite[Theorem~4.2]{Takanashi}, for every irreducible
$\sigma$ this normalized induction is irreducible when $sf$
is sufficiently close to zero and avoids the relative root
hyperplanes. The parameter line is one-dimensional and every
relative root hyperplane in it is the origin. The exceptional set for~\eqref{op:injection}
is finite in the one-dimensional character torus. Since
$s\mapsto |f|^s$ is locally open, we can choose $s$ in this
punctured neighborhood with $|f|^s$ outside that finite set. Theorem~\ref{ec:gp1}, transported by
$d$, bounds the right side of~\eqref{op:injection} by one.
Since $K_x$ and $K$ are conjugate in $M$, the desired bound follows.
\end{proof}

The argument also applies to a general symmetric pair, giving the
following transfer principle.

\begin{proposition}\label{op:general}
Let $(\mathbf R,\mathbf S)$ be a reductive symmetric pair over $F$,
with $\mathbf S$ an open algebraic subgroup of the fixed group.
Let $\mathbf P=\mathbf L\mathbf U$ be opposite to its image under
the involution, with $\mathbf L$ the stable Levi, and let
$D=\mathbf L(F)\cap\mathbf S(F)$. Suppose that for each irreducible
admissible $\rho$ of $\mathbf L(F)$ the Blanc--Delorme open-period set
contains a parameter $\chi$ for which $i_P^R(\rho\chi)$ is irreducible.
Then GP1 for $(R,S)$ implies GP1 for $(L,D)$.
\end{proposition}

\begin{proof}
The half-modulus and the connected anti-invariant unramified
characters are trivial on $D$. Write $\sigma$ for the involution.
For $d\in D$ and anti-invariant $\chi$, we have
$\chi(d)=\chi(\sigma(d))=\chi(d)^{-1}$. Since $\chi$ lies in a
connected family through the trivial character, $\chi(d)=1$.
Likewise, $\delta_P(d)=\delta_{\sigma(P)}(d)=\delta_P(d)^{-1}$
is positive and hence equal to one.

The theorem of Blanc and Delorme therefore
embeds $\operatorname{Hom}_D(\rho,\mathbf 1)$ into the $S$-period
space of $i_P^R(\rho\chi)$ for the chosen parameter. GP1 for
this irreducible representation gives the desired bound.
\end{proof}

\begin{remark}\label{op:general-hypothesis}
For a connected ambient group $\mathbf R$, the hypothesis of
Proposition~\ref{op:general} is always satisfied.
By \cite[Theorem~4.2]{Takanashi}, the induction of $\rho$ twisted by
an unramified character with parameter $\nu$ is irreducible for $\nu$
in a neighborhood of zero outside the hyperplanes $\alpha^\vee(\nu)=0$,
where $\alpha$ runs over the roots of the split center of $\mathbf L$
in $\mathbf R$. The involution maps every such root occurring in
$\mathbf P$ to a root of the opposite parabolic, so no coroot
$\alpha^\vee$ is fixed by it; consequently no such hyperplane contains
the space of anti-invariant parameters. The anti-invariant parameters
near zero outside these hyperplanes map onto a nonempty open subset of
the torus of anti-invariant unramified characters, and this subset
meets the nonempty Zariski open set supplied by Blanc--Delorme.
\end{remark}

\section{The simply connected and adjoint forms of \texorpdfstring{$E_6$}{E6}}
\label{cf:section}

It remains to pass from $\mathrm{GE}_6(F)$ to the two semisimple forms of
$E_6(F)$. The simply connected case uses extension of the central
character followed by induction from a finite-index subgroup.
The adjoint case follows by inflation along a surjective map. Set
\[
 \mathbf E=\mathbf M_{\mathrm{der}},\qquad
 E=\mathbf E(F),\qquad Z=Z(\mathbf M)(F),\qquad K=\mathbf K(F).
\]
Then $\mathbf E\simeq E_6^{\mathrm{sc}}$, $K\subset E$, and
\begin{equation}\label{cf:centraldata}
 \ker f=\mathbf E,\qquad f(\lambda(t))=t^3,
 \qquad Z(\mathbf M)\cap\mathbf E=\lambda(\mu_3).
\end{equation}

\begin{proposition}\label{cf:transfer}
If $(M,K)$ has GP1 for all irreducible smooth admissible representations, then so do $(E,K)$ and $(E_6^{\mathrm{ad}}(F),K)$.
\end{proposition}

\begin{proof}
Let $M_1=ZE$. The vanishing $H^1(F,\mathbf E)=1$ for a simply
connected semisimple group over $F$
\cite[Theorem~6.5 and Remark~6.6]{GPrasad} implies the surjectivity of
$f:M\to F^\times$. Equation~\eqref{cf:centraldata} therefore gives
\begin{equation}\label{cf:index}
 M_1=f^{-1}((F^\times)^3),\qquad
 M/M_1\simeq F^\times/(F^\times)^3.
\end{equation}
As in~\eqref{ti:rational-quotients}, this quotient is finite.
The differential of cubing at the identity is multiplication by
$3$, invertible over $F$ even in residue characteristic three.
Thus $M_1$ is open and normal in $M$.

Fix an irreducible smooth admissible representation $\tau$ of $E$.
Its action on the finite central subgroup $A=Z\cap E$ is a character
$\omega$. Choose a compact open subgroup $U$ of $Z$ with $U\cap A=\{1\}$.
The formula $au\mapsto\omega(a)$ defines a character of $AU/U$.
Since $\mathbb C^\times$ is divisible, this character extends to $Z/U$.
Pulling back this character gives a smooth character $\chi$ of $Z$ extending $\omega$.

On the space of $\tau$, define
\[
 \tau_1(ze)=\chi(z)\tau(e),\qquad z\in Z,\quad e\in E.
\]
Agreement on $A$ ensures that the formula is well defined.
Since the restriction to $E$ is irreducible, so is $\tau_1$. The central multiplication map $Z\times E\to M_1$ is
open, since it is a characteristic-zero local Lie group homomorphism
with surjective differential. Hence $\tau_1$ is smooth. For
admissibility, if $C\subset M_1$ is compact open, then
\[
 \tau_1^C\subset\tau^{C\cap E},
\]
and the right side is finite dimensional.

Now induce to the full group:
\[
 V=\operatorname{Ind}_{M_1}^{M}\tau_1.
\]
Its restriction to $M_1$ is the finite direct sum of the conjugates
of $\tau_1$, so it is semisimple of finite length. It follows that
$V$ has finite length as an $M$-module. Admissibility follows from induction from the finite-index subgroup.

Choose an irreducible quotient $V\twoheadrightarrow\pi$. Frobenius
reciprocity gives a nonzero $M_1$-map
\[
 \tau_1\longrightarrow\pi|_{M_1}.
\]
This map is injective. Its image is a direct summand because
$\pi|_{M_1}$ is a quotient of the semisimple finite-length module
$V|_{M_1}$. Let $p:\pi|_{M_1}\to\tau_1$ be a projection onto
this summand. Precomposition with $p$ gives an injection
\begin{equation}\label{cf:periodinjection}
 \operatorname{Hom}_{K}(\tau,\mathbf1)
 \lhook\joinrel\longrightarrow
 \operatorname{Hom}_{K}(\pi,\mathbf1).
\end{equation}
Since $K\subset E$ and $\tau_1|_E=\tau$, the bound for $M$
now gives the bound for $E$.

For the adjoint form, the kernel of
$\mathbf M\to E_6^{\mathrm{ad}}$ is the split center of $\mathbf M$.
By Hilbert~90 the map $M\to E_6^{\mathrm{ad}}(F)$ is surjective. Inflation along this map preserves irreducibility and also
admissibility, since the quotient map is open and
sends compact open subgroups to compact open subgroups. The map
restricts to an isomorphism on $\mathbf K$, whose center is trivial.
The period space is consequently unchanged, and the bound for $M$
proves the adjoint assertion.
\end{proof}

\begin{corollary}\label{cf:corollary}\label{intro:e6}
Let $F$ be a finite extension of $\mathbb Q_p$. Both
$(E_6^{\mathrm{sc}}(F),F_4(F))$ and $(E_6^{\mathrm{ad}}(F),F_4(F))$
have GP1 for all irreducible smooth admissible complex representations.
\end{corollary}

\begin{proof}
Apply Proposition~\ref{cf:transfer} to Theorem~\ref{gp:ge6}.
\end{proof}

\bibliographystyle{amsalpha}
\bibliography{references}
\end{document}